%% file: main.tex
\documentclass[a4paper,11pt,reqno]{amsart}
\input{macros}
\input{lean-names}

\pdftrailerid{}
\hypersetup{pdftitle={Random assignment on regular bipartite graphs},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title[Random assignment on regular bipartite graphs]{Random assignment on regular bipartite graphs}
\author{Emma Vine}
\email{emma.vine000@gmail.com}

\begin{abstract}
Give the edges of a $d$-regular bipartite graph on $n+n$ vertices independent exponential costs of mean one, and let $C$ be the least cost of a perfect matching. We prove that $dC/n$ converges to $\pi^2/6$ in every $L^p$ as $d\to\infty$, uniformly over all simple $d$-regular bipartite graphs. This is Conjecture~1 of Frieze and Johansson; no assumption of expansion or connectivity is needed. The proof compares the graph with $K_{d,d}$, for which the limit is Aldous's theorem. For matchings that may leave vertices uncovered at a fixed price, a local rule shows that the least cost depends, up to a small error, only on the degree. The main step is then to show that perfect matchings are not much more expensive. For this the dual prices of the optimal matching are replaced, at a small cost, by prices that depend on only $o(n)$ parameters. For exponential costs the theorem has been proved formally in Lean~4, including the limit for complete graphs. We also consider costs whose distribution function behaves like $t^s$ near zero. The limit is then the same for all simple regular bipartite graphs if $s>1/2$ and they have finite mean, and this is false if $s\le1/2$.
\end{abstract}

\maketitle

\input{sections/01-introduction}
\input{sections/02-setting}
\input{sections/03-prices}
\input{sections/04-local}
\input{sections/05-comparison}
\input{sections/06-example}
\input{sections/07-other-laws}
\input{sections/08-threshold}
\input{sections/09-formal}

\appendix
\input{sections/appendix-complete}

\input{sections/declaration}

\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}

%% file: macros.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{url}
\usepackage{needspace}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{theorem}[lemma]{Theorem}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\allowdisplaybreaks[2]

\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dif}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\grad}{\nabla}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\norm}[1]{\lVert #1\rVert_x}
\newcommand{\Lp}[1]{\lVert #1\rVert_p}
\newcommand{\mass}{\mathcal{P}}
\newcommand{\Kset}{\mathcal{K}}
\newcommand{\tests}{\mathcal{H}}
\DeclareMathOperator{\clip}{clip}
\DeclareMathOperator{\im}{im}

\newcommand{\originaltools}{Astra~6.3}
\newcommand{\formalstatus}{Theorem~\ref{thm:main} for exponential costs has been checked by the Lean kernel, as described in Section~\ref{sec:formal}. The results listed at the end of that section have not been checked in this way.}

%% file: lean-names.tex
\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}
\newcommand{\leanversion}{4.36.0}   % version of Lean and of Mathlib
\newcommand{\leanrepository}{\url{https://github.com/emmavine/asymptotic-combinatorics} (folder \leanname{random-assignment/lean})}
\newcommand{\leanfilestatement}{\leanname{Challenge.lean}}
\newcommand{\leanfilesolution}{\leanname{Solution.lean}}
\newcommand{\leanfilecheck}{\leanname{check.sh}}
\newcommand{\leanmain}{\leanname{AssignmentStatement.uniformLimit}}
\newcommand{\leanconjecture}{\leanname{AssignmentStatement.conjectureOne}}
\newcommand{\leancomplete}{\leanname{AssignmentStatement.completeGraphFormula}}
\newcommand{\leanring}{\leanname{AssignmentStatement.ringExample}}

%% file: sections/01-introduction.tex
\section{Introduction}\label{sec:intro}

\subsection{The main result}
Let $G$ be a bipartite graph with $n$ vertices on each side. Give its edges independent random costs, and let $C(G)$ be the least total cost of a perfect matching of $G$. For the complete graph $K_{n,n}$ and exponential costs of mean one, this is the random assignment problem, and a celebrated theorem of Aldous~\cite{Ald01} says that $\E\,C(K_{n,n})\to\pi^2/6$.

Now let $G$ be $d$-regular. Such a graph always has a perfect matching. The cheapest edge at a given vertex costs $1/d$ on average, so $C(G)$ is of order at least $n/d$. Frieze and Johansson conjectured that the constant is the same as for the complete graph, whatever the regular graph is \cite[Conjecture~1]{FJ17}. We prove this.

\begin{maintheorem}\label{thm:main}
Let $1\le p<\infty$ and $\eps>0$. There are $d_0$ and $c>0$, depending only on $p$ and $\eps$, with the following property. Let $n\ge d\ge d_0$, let $G$ be any simple $d$-regular bipartite graph on $n+n$ vertices, and let the edges have independent exponential costs of mean one. Then
\[
   \Bigl\lVert \frac dn\,C(G)-\frac{\pi^2}6\Bigr\rVert_{p}\le\eps
   \qquad\text{and}\qquad
   \PP\Bigl(\Bigl|\frac dn\,C(G)-\frac{\pi^2}6\Bigr|>\eps\Bigr)\le\e^{-cn}.
\]
The same holds if the costs are uniform on $[0,1]$.
\end{maintheorem}

For exponential costs this theorem has also been proved formally, in Lean~4 (Section~\ref{sec:formal}).

In particular $\E\,C(G)=(1+o(1))\frac nd\frac{\pi^2}6$ as $d\to\infty$, where the error term depends only on $d$. The degree may grow as slowly as one likes with respect to $n$, and nothing is assumed about expansion or connectivity: the theorem covers disjoint unions of copies of $K_{d,d}$, long chains of dense blocks joined by a few edges, and the $d$-dimensional cube.

The other two assumptions are needed. If $d$ stays bounded, the limit may change: for $d=1$ the only perfect matching costs $n$ on average, so $dC/n\to1$. The graph also has to be simple. Take $n$ disjoint bundles of $d$ parallel edges. The best matching takes the cheapest edge of every bundle, which costs $1/d$ on average, and again $dC/n\to1$.

\subsection{What was known}
\emph{Complete graphs.} The limit $\pi^2/6$ for $K_{n,n}$ was predicted by M\'ezard and Parisi~\cite{MP87} and proved by Aldous~\cite{Ald01}. Parisi~\cite{Par98} conjectured the exact formula
\begin{equation}\label{eq:parisi}
   \E\,C(K_{n,n})=H_2(n),\qquad H_2(n)=\sum_{j=1}^n\frac1{j^2},
\end{equation}
which was proved independently by Linusson and W\"astlund~\cite{LW04} and by Nair, Prabhakar and Sharma~\cite{NPS05}. A short proof was found later by W\"astlund~\cite{Was09}; we include a version of it in Appendix~\ref{app:complete}. The case of disjoint unions of copies of $K_{d,d}$ follows at once, by adding the means over the blocks.

\emph{Sparser graphs.} We cite the papers \cite{FJ17} and~\cite{Fri21} from their arXiv versions, arXiv:1504.00312v5 and arXiv:2004.12986v6. We have not compared these with the journal versions. Frieze and Johansson~\cite{FJ17} proved that $\E\,C(G)\sim\pi^2/(6p)$ for almost all graphs $G=G_{n,n,p}$ when $np/(\log n)^2\to\infty$. These graphs are not regular. For regular graphs they stated the conjecture above, for the mean and ``under some possibly mild restrictions''. The first version of the preprint (arXiv:1504.00312v1, April 2015) announced the result for all regular bipartite graphs; it was withdrawn in May 2015, and the versions that followed state it as a conjecture.

Frieze~\cite[Theorem~3]{Fri21} considered an $\alpha n$-regular bipartite graph with sides $A$ and $B$ of size $n$ which is pseudo-random, in the sense that any two vertices of $A$ have $\alpha^2n+O(n^{1-\eps})$ common neighbours. He proved that $\E\,C\sim\pi^2/(6\alpha)$ after the addition of $m$ random edges, provided that $m/n^{49/25}\to\infty$ and $m=o(n^2)$. It follows from our results that neither the pseudo-randomness nor the lower bound on $m$ is needed (Corollary~\ref{cor:added}). The same paper proposes a family of regular graphs as a counterexample to the conjecture. In Section~\ref{sec:example} we compute the cost for this family in full detail. The result is compatible with the conjecture.

\emph{Related problems.} The question has a model in the work of Beveridge, Frieze and McDiarmid~\cite{BFM98} on minimum spanning trees of $d$-regular graphs, where the limit is that of the complete graph, scaled by $n/d$, under a mild expansion assumption. When the degree stays bounded, the limits depend on the degree; matchings of maximum weight in this regime are studied in \cite{GNS06,ELMP26,LS25}, and physicists have applied the cavity method to random regular graphs of fixed degree~\cite{PPS20}.

To our knowledge Theorem~\ref{thm:main} is new in this generality. We searched the literature for an earlier proof and found none, but the search was not exhaustive.

\subsection{The idea of the proof}\label{ss:idea}
Multiply all costs by $d$, so that the least cost of a perfect matching becomes $C_\infty=dC(G)$, a quantity of order $n$. Fix a large number $\lambda$ and consider matchings that may leave vertices uncovered, with a penalty $\lambda$ for every missing edge:
\[
   C_\lambda=\min_M\Bigl\{\sum_{e\in M}(\text{cost of }e)+\lambda(n-|M|)\Bigr\}\le C_\infty .
\]
Edges of cost more than $\lambda$ are useless here. The remaining edges, which we call open, form a sparse random graph with about $\lambda$ edges per vertex.

An almost optimal matching for $C_\lambda$ can be found by a local rule: the use that is made of an edge depends only on the open edges within a bounded distance. Now explore the open edges around a given edge of $G$. Whenever we enter a new vertex, we find $d-1$ further edges with fresh independent costs. This continues until we come back to a vertex already visited. As $G$ is simple and $d$ is large, such a return is unlikely. So what the local rule sees depends on the degree $d$, but hardly on the graph. In particular $C_\lambda/n$ is on average nearly the same for $G$ as for the complete graph $K_{d,d}$, which has the same degree.

It remains to show, for $G$ and for $K_{d,d}$, that $C_\infty-C_\lambda$ is small compared with $n$ when $\lambda$ is large. The theorem then follows from the known limit for $K_{d,d}$. A nearly optimal matching for $C_\lambda$ leaves at most $O(n/\lambda)$ vertices uncovered on each side. One could try to repair it by hand, but the uncovered vertices of the two sides may be very far apart, or separated by a bottleneck of $G$; this is where expansion would seem to be needed.

We avoid any repair by using duality. There are prices $f$ on the vertices such that $f_i-f_j$ is at most the cost of the edge $ij$ and $\sum_if_i-\sum_jf_j=C_\infty$. Let $m$ be the matching produced by the local rule. (It is a fractional matching, but this makes no difference here.) It contains each edge with probability close to $\alpha/d$, where $\alpha$ is close to one. If the prices were fixed in advance, the law of large numbers would give
\[
   \text{cost of }m\ \ge\ \sum_{ij\in m}(f_i-f_j)\ \approx\ \frac\alpha d\sum_{ij\in E(G)}(f_i-f_j)\ =\ \alpha\,C_\infty ,
\]
because every vertex has degree $d$. This is the comparison we want. The difficulty is that the optimal prices depend on all the costs. The approximation must therefore hold for all possible price vectors at once. These have $2n$ free coordinates, too many for a union bound against probabilities of size $\e^{-cn}$.

The remedy is to reduce the number of parameters. Choose a random set of $o(n)$ vertices, the centres, so that almost every other vertex has a centre among its neighbours, and replace the price of each vertex by the price of a neighbouring centre. For fixed prices the total change is $O(n)$ on average, because each vertex chooses its centre almost uniformly among its neighbours. The effect of this change on the comparison is small for another reason: changing the price of one vertex $v$ by a bounded amount changes both sides of the comparison by the same amount if $v$ is covered by $m$, and few vertices are uncovered. After this replacement only $o(n)$ parameters are left, and the union bound works. One more ingredient is needed, a bound showing that very large price differences contribute little; this is Section~\ref{sec:prices}.

\subsection{Other costs and weighted graphs}
The proof uses little about the cost distribution beyond its behaviour near zero. Let $Z$ be a nonnegative random variable with distribution function $F$ such that, for some $0<s<\infty$,
\begin{equation}\label{eq:near}
   \frac{F(t)}{t^s}\longrightarrow1\qquad(t\downarrow0).
\end{equation}
Such laws are said to have pseudo-dimension $s$; that the limit is $1$ is only a normalization, which can be achieved by multiplying $Z$ by a constant. Exponential costs of mean one and uniform costs have $s=1$. The natural scale is now $n\,d^{-1/s}$, and we write
\[
   Y_G=\frac{d^{1/s}}n\,C(G).
\]

\begin{maintheorem}\label{thm:phase}
Let $1\le p<\infty$, let $F$ satisfy~\eqref{eq:near}, and suppose $\E Z^p<\infty$. There are constants $\gamma_s\in(0,\infty)$, depending only on $s$, with $\gamma_1=\pi^2/6$, such that the following hold.
\begin{enumerate}
\item For $G=K_{n,n}$ and every $s>0$, $Y_G\to\gamma_s$ in $L^p$ as $n\to\infty$.
\item If $s>1/2$, then $Y_G\to\gamma_s$ in $L^p$ along every sequence of simple $d$-regular bipartite graphs with $d\to\infty$.
\item There is a constant $K=K(F,p)$ such that $\Lp{Y_G}\le K(1+d^{1/s-2})$ for all $d\ge1$ and all simple $d$-regular bipartite graphs $G$.
\item There are $c=c(F)>0$ and connected simple $d$-regular bipartite graphs $G_d$, for all large $d$, such that as $d\to\infty$
\[
  \PP(Y_{G_d}\ge\gamma_{1/2}+c)\to1\quad\text{if }s=\tfrac12,\qquad
  \PP(Y_{G_d}\ge c\,d^{1/s-2})\to1\quad\text{if }0<s<\tfrac12 .
\]
\end{enumerate}
\end{maintheorem}

Thus $s=1/2$ is the threshold for universality, and the order in~(3) is the right one. Part~(1) is essentially known: convergence in probability was proved by Aldous for $s=1$, by W\"astlund~\cite{Was12} for $s\ge1$ and by Larsson~\cite{Lar21} for $0<s<1$. We include it because the proof gives it at no extra cost. We know of no earlier version of the other parts, nor of Theorem~\ref{thm:matrix} below, with the same reservation as for Theorem~\ref{thm:main}.

The regularity of the graph enters only through the fact that the weights $1/d$ on the edges add up to one at every vertex. Let $x=(x_{ij})$ be a doubly stochastic $n\times n$ matrix, and let $E$ be the set of its positive entries, seen as the edges of a bipartite graph. Give $e\in E$ the cost
\begin{equation}\label{eq:W}
   W_e=x_e^{-1/s}Z_e,\qquad Z_e\text{ independent with distribution function }F,
\end{equation}
and let $C_\infty=C_\infty(x)$ be the least cost of a perfect matching contained in $E$. If $s=1$ and the $Z_e$ are exponential, then $W_e$ is exponential with rate $x_e$. If $x_e=1/d$ on the edges of a $d$-regular graph $G$, then $C_\infty/n=Y_G$. Put
\begin{equation}\label{eq:diffuse}
   a(x)=\frac1n\sum_{e\in E}x_e^2,\qquad \delta(x)=\max_{e\in E}x_e,\qquad m_*(x)=\min_{e\in E}x_e .
\end{equation}

\begin{maintheorem}\label{thm:matrix}
Let $1\le p<\infty$, let $F$ satisfy~\eqref{eq:near}, and suppose $\E Z^p<\infty$. Consider a sequence of doubly stochastic matrices.
\begin{enumerate}
\item If $s\ge1$ and $a(x)\to0$, then $C_\infty/n\to\gamma_s$ in $L^p$. If moreover there is $c>0$ with
\begin{equation}\label{eq:tail}
   \PP(Z>t)\le\e^{-ct^s}\qquad\text{for all }t\ge0,
\end{equation}
then for every $\eps>0$ there is $c_\eps>0$ such that $\PP(|C_\infty/n-\gamma_s|>\eps)\le\e^{-c_\eps n}$ for all large $n$.
\item If $0<s<1$, put $U=\delta(x)\,m_*(x)^{-(1-s)/s}$. Then $\Lp{C_\infty/n}\le K(1+U)$ with $K=K(F,p)$, and if $U\to0$ then $C_\infty/n\to\gamma_s$ in $L^p$.
\end{enumerate}
\end{maintheorem}

For $x_e=1/d$ we have $a(x)=1/d$ and $U=d^{1/s-2}$. The condition $a(x)\to0$ allows a small proportion of large entries, and even of entries equal to one. For the constant matrix $x_{ij}=1/n$ the convergence holds for every $s>0$, by Theorem~\ref{thm:phase}(1), even when $U$ does not tend to zero.

\subsection{A numerical illustration}
Table~\ref{tab:num} shows simulated values of $dC/n$ for exponential costs. The ring is the family discussed in Section~\ref{sec:example}: copies of $K_{d,d}$, each with one edge removed, joined in a cycle by single edges. The band graph joins $i$ to $i,i+1,\dots,i+d-1$ modulo $n$. For the disjoint union of copies of $K_{d,d}$ the exact mean is $H_2(d)$, by~\eqref{eq:parisi}. The graphs in these three columns are poor expanders. Each matching was computed by the method of successive shortest augmenting paths, and its optimality was checked with a dual solution: the relative duality gap was below $2\cdot10^{-14}$ in all cases. The program \texttt{assignment.cpp} and a script that recomputes the table (random seed $20261223$) are distributed with the paper. Such computations illustrate the theorem; they are not used in the proof.

\begin{table}[ht]
\centering
\begin{tabular}{rcccc}
\toprule
$d$ & $H_2(d)$ & union of $K_{d,d}$ & ring & band\\
\midrule
$8$   & $1.5274$ & $1.5311\ (22)$ & $1.5608\ (24)$ & $1.6687\ (27)$\\
$16$  & $1.5843$ & $1.5847\ (21)$ & $1.5900\ (21)$ & $1.6499\ (22)$\\
$32$  & $1.6142$ & $1.6129\ (21)$ & $1.6152\ (21)$ & $1.6443\ (21)$\\
$64$  & $1.6294$ & $1.6289\ (20)$ & $1.6299\ (20)$ & $1.6436\ (21)$\\
$128$ & $1.6372$ & $1.6366\ (26)$ & $1.6369\ (27)$ & $1.6465\ (23)$\\
\bottomrule
\end{tabular}
\medskip
\caption{Average of $dC/n$ over $24$ independent draws of the costs, for $n=12800$. In parentheses, the standard error of the average (sample standard deviation divided by $\sqrt{24}$), in units of the last digit. The limit is $\pi^2/6=1.6449\ldots$ For the $d$-dimensional cube with $d=16$, where $n=32768$, eight draws gave $1.6448\ (29)$, with the standard error computed in the same way.}\label{tab:num}
\end{table}

\subsection{Organization}
Sections~\ref{sec:setting} to~\ref{sec:comparison} contain the complete proof of Theorem~\ref{thm:main}. They are written for a doubly stochastic matrix $x$ and, where this costs nothing, for a general exponent $s$. A reader interested only in Theorem~\ref{thm:main} can take $s=1$ and $x_e=1/d$ throughout. Section~\ref{sec:setting} fixes the notation. Section~\ref{sec:prices} studies the dual prices, Section~\ref{sec:local} the problem with penalties, and Section~\ref{sec:comparison} puts the two together. The only external input is the formula~\eqref{eq:parisi} for complete graphs, which is proved in Appendix~\ref{app:complete}. Section~\ref{sec:example} treats Frieze's example and the effect of adding edges. Sections~\ref{sec:other} and~\ref{sec:threshold} concern other cost distributions and general weights: the first proves the positive parts of Theorems~\ref{thm:phase} and~\ref{thm:matrix}, the second constructs the graphs in part~(4) of Theorem~\ref{thm:phase}. Section~\ref{sec:formal} describes the formal verification and lists what it does not cover.

%% file: sections/02-setting.tex
\section{Setting}\label{sec:setting}

\subsection{Weights and costs}
Let $L$ and $R$ be the two sides, with $|L|=|R|=n$. Throughout, $x$ is a doubly stochastic matrix with rows indexed by $L$ and columns by $R$, $E$ is the set of its positive entries, and we write $e=ij$ for an edge with $i\in L$ and $j\in R$. The costs are $W_e=x_e^{-1/s}Z_e$ as in~\eqref{eq:W}, where the law of the $Z_e$ satisfies~\eqref{eq:near}. The graph with edge set $E$ has a perfect matching by Hall's theorem, and $C_\infty$ is the least cost of one.

\emph{For Theorem~\ref{thm:main}, take $s=1$ and $x_e=1/d$ on the edges of $G$. Then $W_e=d\,Z_e$ and $C_\infty=d\,C(G)$.}

Since the rows of $x$ sum to one, $\sum_{e\in E}x_e=n$. The number $a(x)=\frac1n\sum_ex_e^2$ lies between $1/n$ and $1$, by the Cauchy--Schwarz inequality in each row and because $x_e\le1$. We call a sequence of matrices \emph{diffuse} if $a(x)\to0$; then $n\to\infty$. For a $d$-regular graph, $a(x)=1/d$.

Until Section~\ref{sec:other} we assume, when $s\ge1$, that the law of $Z$ also satisfies the tail bound~\eqref{eq:tail}. Exponential costs of mean one satisfy it with $s=c=1$, and so do uniform costs, since $1-t\le\e^{-t}$.

\subsection{Conventions}
Most statements below concern a sequence of matrices, with $s$ and the law of $Z$ fixed. We do not show the index of the sequence. The symbols $o(\cdot)$ and ``for all large $n$'' refer to this sequence. Letters such as $c'$ denote positive constants that do not depend on the index and may change from line to line. Uniformity over graphs is recovered at the end by a compactness argument, in the proof of Theorem~\ref{thm:main}.

All the random objects below, such as optimal prices or a price vector that violates a given inequality, can be chosen as measurable functions of the costs, since they are described by finitely many piecewise linear inequalities. We shall not comment on this again.

\subsection{Duality}
For a vector $f\in\R^{L\cup R}$, which we call a vector of \emph{prices}, and for $g\in\R^E$, put
\[
   (\grad f)_{ij}=f_i-f_j,\qquad \norm g=\sum_{e\in E}x_e|g_e|,\qquad \mass(g)=\sum_{e\in E}x_e(g_e)_+ ,
\]
where $(t)_+=\max(t,0)$. The prices $f$ are \emph{feasible} if $(\grad f)_e\le W_e$ for all $e\in E$; we write $\grad f\le W$. Define
\[
   J(f)=\sum_{i\in L}f_i-\sum_{j\in R}f_j=\sum_{e\in E}x_e(\grad f)_e .
\]
The two expressions agree because the rows and the columns of $x$ sum to one. This identity is the main way in which regularity is used.

By the Birkhoff--von Neumann theorem, every doubly stochastic matrix supported in $E$ is a convex combination of perfect matchings contained in $E$. Hence $C_\infty$ is the value of a linear program, and duality gives
\begin{equation}\label{eq:dual}
   C_\infty=\max_{\grad f\le W}J(f).
\end{equation}
If $J(f)\ge0$, then the negative part of $\grad f$ has at most the mass of its positive part, so that
\begin{equation}\label{eq:halfnorm}
   \norm{\grad f}\le2\,\mass(\grad f).
\end{equation}
Also $J(f)\le\mass(\grad f)$ for all $f$.

\subsection{What we need to know about the prices}
The comparison in Section~\ref{sec:comparison} uses only the following properties.

\begin{definition}\label{def:controlled}
A diffuse sequence has \emph{controlled prices} if there is $B<\infty$, and for each $u>0$ there is $H=H(u)<\infty$, such that with probability $1-o(1)$ every feasible $f$ with $J(f)\ge0$ satisfies
\begin{align}
   \norm{\grad f}&\le Bn,\label{eq:C1}\\
   \sum_{e\in E}x_e\pos{(\grad f)_e-H}&\le un,\label{eq:C2}
\end{align}
and if in addition $\sup\E(C_\infty/n)^p<\infty$ for every $p<\infty$, the supremum being over the sequence. The prices are \emph{exponentially controlled} if, for each $u>0$, the exceptional probability is at most $\e^{-c'n}$ for all large $n$, with $c'>0$ depending on $u$.
\end{definition}

The first property says that the prices are not too large on average, the second that large price differences do not carry a significant part of the total.

%% file: sections/03-prices.tex
\section{Bounds for the dual prices}\label{sec:prices}

In this section $s\ge1$ and~\eqref{eq:tail} holds. We prove the following statement.

\begin{proposition}\label{prop:controlled}
Let $s\ge1$, and let the law of $Z$ satisfy~\eqref{eq:near} and~\eqref{eq:tail}. Then every diffuse sequence has exponentially controlled prices.
\end{proposition}

The bound~\eqref{eq:tail} gives $\PP(W_e>t)\le\exp(-cx_et^s)$. By coupling quantiles we can find independent random variables $Y_e$, $e\in E$, with
\begin{equation}\label{eq:Y}
   W_e\le Y_e\quad\text{and}\quad\PP(Y_e>t)=\exp(-c\,x_et^s)\qquad(t\ge0).
\end{equation}
If $\grad f\le W$ then $\grad f\le Y$. We show that $Y$ does not allow large prices.

\subsection{Few constraints are active}
A maximum of a concave function under many random constraints is determined by a few of them, at most as many as the dimension. Lemma~\ref{lem:half} exploits this in the following way: split the random constraints into two independent halves; with a probability that is exponentially small only in the dimension, the first half alone determines the maximum, and then the second half is an independent test that the maximum has to pass. The same principle appears in the theory of random convex programs~\cite{CG08}.

\begin{lemma}\label{lem:half}
Let $s>0$, and let $Y$ be as in~\eqref{eq:Y}. Let $D\subset\R^E$ be a deterministic compact polytope of affine dimension at most $k$. Fix a continuous concave function $\Phi$ on $D$. When $D\cap\{g\le Y\}$ is nonempty, let $g^*$ be the point at which $\Phi$ attains its maximum on this set, ties being broken lexicographically. Then for all $z>0$
\[
   \PP\Bigl(g^*\text{ exists and }\sum_{e\in E}x_e\pos{g^*_e}^s\ge z\Bigr)\le2^k\e^{-cz/2}.
\]
\end{lemma}

\begin{proof}
Write $Y_e=\min(Y'_e,Y''_e)$, where all $Y'_e$ and $Y''_e$ are independent with $\PP(Y'_e>t)=\PP(Y''_e>t)=\exp(-cx_et^s/2)$. Almost surely $Y'_e\ne Y''_e$ for all $e$. Conditionally on $Y$, the events $\{Y_e=Y'_e\}$ are independent and have probability $1/2$.

Almost surely, at most $k$ of the equalities $g_e=Y_e$ can hold at the same point $g$ of the affine hull of $D$. Indeed, for any $k+1$ coordinates, the projection of the affine hull onto these coordinates has dimension at most $k$, and the corresponding $k+1$ variables $Y_e$ have a joint density.

Let $I$ be the set of $e$ with $g^*_e=Y_e$. It is a function of $Y$ and has at most $k$ elements, so conditionally on $Y$ the event $\mathcal A=\{Y_e=Y'_e\text{ for all }e\in I\}$ has probability at least $2^{-k}$. We claim that on $\mathcal A$ the point $g^*$ is also the maximizer of $\Phi$ on $D\cap\{g\le Y'\}$, with the same rule for ties. Suppose that this set contains a better point $g'$, either because $\Phi(g')>\Phi(g^*)$ or because $\Phi(g')=\Phi(g^*)$ and $g'$ comes first in the lexicographic rule. For small $\theta>0$ consider $g_\theta=g^*+\theta(g'-g^*)$. If $e\in I$, then $g^*_e$ and $g'_e$ are both at most $Y'_e=Y_e$. If $e\notin I$, then $g^*_e<Y_e$. Hence $g_\theta\le Y$ for small $\theta$. By concavity $\Phi(g_\theta)\ge(1-\theta)\Phi(g^*)+\theta\Phi(g')$, so $g_\theta$ is a better point than $g^*$ in $D\cap\{g\le Y\}$. This is a contradiction.

Let $g^{**}$ be the maximizer for the constraints $g\le Y'$. It depends only on $Y'$. On $\mathcal A$ we have $g^{**}=g^*\le Y''$. Therefore
\begin{align*}
 2^{-k}\,\PP\Bigl(g^*\text{ exists},\ \sum_ex_e\pos{g^*_e}^s\ge z\Bigr)
 &\le\PP\Bigl(g^{**}\text{ exists},\ \sum_ex_e\pos{g^{**}_e}^s\ge z,\ g^{**}\le Y''\Bigr)\\
 &\le\e^{-cz/2},
\end{align*}
because conditionally on $Y'$ the probability of $g^{**}\le Y''$ is $\exp\bigl(-\frac c2\sum_ex_e\pos{g^{**}_e}^s\bigr)$.
\end{proof}

\begin{lemma}\label{lem:net}
Let $s\ge1$. Let $D\subset\R^E$ be a deterministic compact polytope of affine dimension at most $k$ and of diameter at most $2Bn$ in the norm $\norm\cdot$. Then for all $u>0$
\[
   \PP\bigl(\text{there is }g\in D\text{ with }g\le Y\text{ and }\mass(g)\ge un\bigr)
   \le\Bigl[2\Bigl(1+\frac{8B}u\Bigr)\Bigr]^k\exp\Bigl(-\frac{cn}2\Bigl(\frac u2\Bigr)^s\Bigr).
\]
\end{lemma}

\begin{proof}
We may assume that $D$ is nonempty. Choose a maximal subset of $D$ whose points have mutual distances at least $un/2$. The open balls of radius $un/4$ around these points, taken in the affine hull of $D$, are disjoint and contained in a ball of radius $2Bn+un/4$. Comparing volumes, we see that there are at most $(1+8B/u)^k$ points, and every $g\in D$ is at distance at most $un/2$ from one of them.

For each point $b$ of the net consider the linear function $\Phi_b(g)=\sum_{e:\,b_e>0}x_eg_e$. Clearly $\Phi_b\le\mass$. Moreover
\[
   \mass(g)-\Phi_b(g)=\sum_{e:\,b_e>0}x_e(g_e)_-+\sum_{e:\,b_e\le0}x_e(g_e)_+\le\norm{g-b},
\]
because $|g_e|\le|g_e-b_e|$ for every nonzero term on the left. Here $(t)_-=(-t)_+$.

Suppose that $g\in D$ satisfies $g\le Y$ and $\mass(g)\ge un$. Choose $b$ with $\norm{g-b}\le un/2$. Then $\Phi_b(g)\ge un/2$, so the maximizer $g^*$ of $\Phi_b$ on $D\cap\{g\le Y\}$ satisfies $\mass(g^*)\ge\Phi_b(g^*)\ge un/2$. Since $\sum_ex_e=n$ and $s\ge1$, Jensen's inequality gives $\sum_ex_e\pos{g^*_e}^s\ge n(u/2)^s$. Now apply Lemma~\ref{lem:half} with $z=n(u/2)^s$ for each $b$, and add the bounds.
\end{proof}

\begin{lemma}\label{lem:exp}
Let $s\ge1$. There are constants $B_0,c'>0$, depending only on $c$ and $s$, such that for all $u\ge B_0$
\[
  \PP\bigl(\text{there is }f\text{ with }\grad f\le W,\ J(f)\ge0,\ \mass(\grad f)\ge un\bigr)\le\exp(-c'u^sn).
\]
In particular $\PP(C_\infty\ge un)\le\exp(-c'u^sn)$ for $u\ge B_0$, and all moments of $C_\infty/n$ are bounded by constants that depend only on $c$, $s$ and the order of the moment.
\end{lemma}

\begin{proof}
Suppose that such an $f$ exists. Multiplying it by a number in $(0,1]$ we may assume that $\mass(\grad f)=un$; the constraint $\grad f\le W$ is preserved because the costs are nonnegative. Then $\norm{\grad f}\le2un$ by~\eqref{eq:halfnorm}. So $\grad f$ belongs to $D=\{\grad f:\norm{\grad f}\le2un\}$, a polytope of dimension at most $2n$ and diameter at most $4un$. Lemma~\ref{lem:net} with $k=2n$ and $B=2u$ gives the bound $34^{2n}\exp(-cn(u/2)^s/2)$, which is at most $\exp(-c'u^sn)$ if $u$ is large enough.

For the last statement, let $f$ be optimal in~\eqref{eq:dual}. Then $J(f)=C_\infty\ge0$ and $C_\infty=J(f)\le\mass(\grad f)$.
\end{proof}

\subsection{Centres}
Lemma~\ref{lem:net} is useful when $k$ is small compared with $n$, but the space of all prices has dimension about $2n$. We now replace the price of a vertex by the price of one of its neighbours, chosen in a small random set.

\begin{lemma}\label{lem:stars}
There is a random map $\pi:L\cup R\to L\cup R$, independent of the costs, such that $\pi(\pi(v))=\pi(v)$ for all $v$,
\begin{equation}\label{eq:starnumber}
   \E|\im\pi|\le10\,n\sqrt{a(x)},
\end{equation}
and for every fixed $f\in\R^{L\cup R}$
\begin{equation}\label{eq:starcost}
   \E\sum_{v\in L\cup R}|f_v-f_{\pi(v)}|\le4\norm{\grad f}.
\end{equation}
\end{lemma}

The elements of $\im\pi$ are called \emph{centres}. A centre is its own image, and every other vertex is mapped to a neighbour.

\begin{proof}
Put $\theta=\sqrt{a(x)}\le1$ and mark every vertex independently with probability $\theta$. For a vertex $v$ let $S_v$ be the sum of $x_e$ over the edges $e$ joining $v$ to a marked neighbour. It has mean $\theta$ and variance at most $\theta\sum_{e\ni v}x_e^2$. The centres are the marked vertices and the unmarked vertices $v$ with $S_v<\theta/2$. By Chebyshev's inequality,
\[
   \E|\im\pi|\le2n\theta+\sum_v\frac{\theta\sum_{e\ni v}x_e^2}{(\theta/2)^2}=2n\theta+\frac{8n\,a(x)}\theta=10\,n\sqrt{a(x)} .
\]
A vertex $v$ that is not a centre has $S_v\ge\theta/2$. It chooses $\pi(v)$ among its marked neighbours, the neighbour across $e$ having probability $x_e/S_v\le2x_e/\theta$. As this neighbour is marked with probability $\theta$, the probability that $v$ is mapped to it is at most $2x_e$. Hence the left side of~\eqref{eq:starcost} is at most $\sum_v\sum_{e=vw}2x_e|f_v-f_w|=4\norm{\grad f}$, where every edge is counted from both ends.
\end{proof}

Put $k_n=\lceil10\,n\,a(x)^{1/4}\rceil$. Along a diffuse sequence $k_n=o(n)$, because $a(x)\ge1/n$, and $\PP(|\im\pi|>k_n)\le a(x)^{1/4}\to0$. By Markov's inequality, for each fixed $f$ with $\norm{\grad f}\le Bn$, the two events
\begin{equation}\label{eq:good}
   |\im\pi|\le k_n\qquad\text{and}\qquad\sum_v|f_v-f_{\pi(v)}|\le16Bn
\end{equation}
hold together with probability at least $1/2$ for all large $n$. We always take $\pi$ independent of the costs $W_e$ and of the variables $Y_e$. So this remains true conditionally on the costs when $f$ is a function of the costs.

\subsection{Large price differences}

\begin{lemma}\label{lem:tail}
Let $s\ge1$ and consider a diffuse sequence. For all $B,u>0$ there are $H<\infty$ and $c'>0$ such that for all large $n$, with probability at least $1-\e^{-c'n}$, every $f$ with $\grad f\le W$ and $\norm{\grad f}\le Bn$ satisfies
\[
   \sum_{e\in E}x_e\pos{(\grad f)_e-H}\le un .
\]
\end{lemma}

\begin{proof}
The constant $H=4h$ will be chosen first, and then $n$ is taken large.

\emph{A fixed map.} Fix an idempotent map $\pi$ with at most $k_n$ values, sending each vertex to itself or to a neighbour. We first consider only the prices $f$ with $\norm{\grad f}\le Bn$ and $\sum_v|f_v-f_{\pi(v)}|\le16Bn$. For such $f$ round $f_v-f_{\pi(v)}$ towards zero to a multiple $h\nu_v$ of $h$, $\nu_v\in\Z$. Then $\sum_v|\nu_v|\le M$ with $M=\lfloor16Bn/h\rfloor$. The number of integer vectors $\nu$ with this property is at most
\[
   2^M\binom{2n+M}M ,
\]
since there are $\binom{2n+M}{M}$ choices for the absolute values and at most $2^M$ for the signs. With $y=M/n\le16B/h$, the logarithm of this number, divided by $n$, is at most $y\log2+y\log(\e(2+y)/y)$. This tends to zero as $h\to\infty$, uniformly in $n$.

Now fix $\nu$. For each $f$ with this rounding vector put $g=\grad f$ and
\[
   g'=\grad(f\circ\pi+h\nu)-2h\,\ind ,
\]
where $\ind$ is the vector with all coordinates equal to one. As $f_v$ and $f_{\pi(v)}+h\nu_v$ differ by at most $h$, we have $g-4h\ind\le g'\le g$. The vectors $g'$ lie in an affine subspace of dimension at most $k_n$ which depends only on $\pi$ and $\nu$, and $\norm{g'}\le(B+4h)n$. Let $D$ be the intersection of this subspace with the ball of radius $(B+4h)n$ about the origin. It is a compact polytope of diameter at most $2(B+4h)n$.

If $\sum_ex_e\pos{g_e-4h}>un$ and $g\le W$, then $g'\in D$, $g'\le g\le Y$ and $\mass(g')>un$. By Lemma~\ref{lem:net} the probability that such an $f$ exists, for our fixed $\pi$ and some $\nu$, is at most
\[
   2^M\binom{2n+M}M\Bigl[2\Bigl(1+\frac{8(B+4h)}u\Bigr)\Bigr]^{k_n}\exp\Bigl(-\frac{cn}2\Bigl(\frac u2\Bigr)^s\Bigr).
\]
Choose $h$ so large that the first two factors together are at most $\exp(cn(u/2)^s/8)$ for all $n$. Then, since $k_n=o(n)$, the third factor is at most $\exp(cn(u/2)^s/8)$ for all large $n$. The bound becomes $\exp(-cn(u/2)^s/4)$.

\emph{All prices.} Let $\mathcal B$ be the event that some $f$ violates the lemma, and on $\mathcal B$ let $f$ be one such vector, chosen as a function of the costs. Take $\pi$ random as in Lemma~\ref{lem:stars}. Conditionally on the costs, \eqref{eq:good} holds for this $f$ with probability at least $1/2$. When it does, the event considered in the first part of the proof occurs for the map $\pi$. As $\pi$ is independent of the costs, $\frac12\PP(\mathcal B)\le\exp(-cn(u/2)^s/4)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:controlled}]
Let $B_0$ be as in Lemma~\ref{lem:exp} and $B=2B_0$. Outside an event of probability at most $\exp(-c'B_0^sn)$, every feasible $f$ with $J(f)\ge0$ satisfies $\mass(\grad f)\le B_0n$, hence $\norm{\grad f}\le Bn$ by~\eqref{eq:halfnorm}. This is~\eqref{eq:C1}. Lemma~\ref{lem:tail} with this $B$ gives~\eqref{eq:C2}. The moments of $C_\infty/n$ are bounded by Lemma~\ref{lem:exp}.
\end{proof}

%% file: sections/04-local.tex
\section{Matchings with a penalty}\label{sec:local}

In this section $s>0$ is arbitrary and only~\eqref{eq:near} is assumed; the tail bound~\eqref{eq:tail} is not needed. For $\lambda>0$ put
\begin{equation}\label{eq:Clambda}
   C_\lambda=\min_M\Bigl\{\sum_{e\in M}W_e+\lambda(n-|M|)\Bigr\},
\end{equation}
where $M$ ranges over all matchings contained in $E$, perfect or not. Clearly $C_\lambda\le C_\infty$. Removing from a matching an edge of cost larger than $\lambda$ lowers the value, so only the \emph{open} edges, those with $W_e\le\lambda$, matter.

A \emph{fractional matching} is a vector $m\in[0,\infty)^E$ with $m(v):=\sum_{e\ni v}m_e\le1$ for every vertex $v$. We write $|m|=\sum_em_e$ and $Wm=\sum_eW_em_e$. On a bipartite graph every fractional matching is a convex combination of matchings; in particular $C_\lambda\le Wm+\lambda(n-|m|)$.

It is convenient to speak of the \emph{gain} $g_e=\lambda-W_e\in[0,\lambda]$ of an open edge. For a fractional matching $m$ supported on open edges,
\begin{equation}\label{eq:gain}
   Wm+\lambda(n-|m|)=\lambda n-\sum_eg_em_e .
\end{equation}
So the matching that is optimal in~\eqref{eq:Clambda} maximizes the total gain, and the maximal total gain is $\lambda n-C_\lambda$.

\subsection{A local rule}
We need a nearly optimal fractional matching that is computed locally: the value $m_e$ should depend only on what the graph of open edges looks like near $e$. The \emph{distance} of a vertex from $e$ is its distance in this graph from the nearer end of $e$.

\begin{proposition}\label{prop:rule}
Let $\lambda>0$ and $\eta>0$. There are a rule that associates with the costs a fractional matching $m=m(W)$ supported on open edges, a constant $\Delta<\infty$ and an integer $r$, all depending only on $s$, $\lambda$ and $\eta$, with the following properties.
\begin{enumerate}
\item Along every diffuse sequence, $\E\bigl[Wm+\lambda(n-|m|)\bigr]\le\E\,C_\lambda+\eta n$ for all large $n$.
\item If the costs at one vertex of $L$ are changed in any way, and $m'$ is the new fractional matching, then $\sum_e|m_e-m'_e|\le\Delta$.
\item The value $m_e$ depends only on the open edges whose ends are at distance less than $r$ from $e$, and on their costs. The rule uses no labels: it gives the same value on isomorphic configurations.
\end{enumerate}
\end{proposition}

The idea is to let prices do the work. Each vertex has a price, which has to be paid by an edge that wants to use it. If the edges that find the prices acceptable overload a vertex, its price goes up, otherwise it goes down. After a bounded number of rounds the prices need not have converged, but on average over the rounds they are good enough. Since a round only uses the prices of the neighbours, the result is local. Technically this is a projected gradient descent for the linear programming dual of the matching problem, made smooth by a parameter $\eps$.

\begin{proof}[The rule]
It depends on integers $b,\kappa\ge1$ and a real number $\eps\in(0,1]$, which are chosen below as functions of $s$, $\lambda$ and $\eta$.

\emph{Bounding the degrees.} A left vertex with at most $b$ open edges proposes all of them, and a left vertex with more than $b$ open edges proposes nothing. A right vertex that receives at most $b$ proposals accepts all of them, and a right vertex that receives more than $b$ proposals rejects them all. The accepted edges form the \emph{retained graph}, whose degrees are at most $b$.

\emph{Prices.} Put
\[
   Y=\lambda+\eps b,\qquad \Lambda=\frac{2b\,\e^{\lambda/\eps}}\eps .
\]
For prices $y=(y_v)$, $y_v\ge0$, on the vertices, and for a retained edge $e=uv$, let
\begin{equation}\label{eq:mu}
   \mu_e(y)=\exp\Bigl(\frac{g_e-y_u-y_v}\eps\Bigr),\qquad \ell_v(y)=\sum_{e\ni v}\mu_e(y),
\end{equation}
where the sum is over the retained edges at $v$. We call $\ell_v(y)$ the \emph{load} of $v$. Start with $y^0_v=Y$ for all $v$, and let
\begin{equation}\label{eq:step}
   y^{t+1}_v\ \text{ be the point of }[0,Y]\text{ nearest to }\ y^t_v+\frac{\ell_v(y^t)-1}\Lambda .
\end{equation}

\emph{The matching.} For a retained edge $e=uv$ put
\begin{equation}\label{eq:mt}
   m^t_e=\frac{\mu_e(y^t)}{\max\{1,\ell_u(y^t),\ell_v(y^t)\}},\qquad m_e=\frac1\kappa\sum_{t=0}^{\kappa-1}m^t_e ,
\end{equation}
and $m_e=0$ for all other edges. At each vertex $v$ the sum of the $m^t_e$ is at most $\ell_v(y^t)/\max\{1,\ell_v(y^t)\}\le1$, so $m$ is a fractional matching.
\renewcommand{\qedsymbol}{}
\end{proof}

\begin{lemma}\label{lem:descent}
Let $H$ be a finite graph with vertex set $V$, with degrees at most $b$ and gains $g_e\in[0,\lambda]$ on its edges. Define $m$ on $H$ by \eqref{eq:mu}--\eqref{eq:mt}. Then for every matching $M$ of $H$
\[
   \sum_{e\in M}g_e\le\sum_eg_em_e+\varrho\,|V|,\qquad
   \varrho=(Y+1+\lambda)\sqrt{\frac{2\Lambda(Y+\eps b)}\kappa}+\frac{\eps b}2 .
\]
\end{lemma}

\begin{proof}
Consider the function
\[
   \Psi(y)=\sum_{v\in V}y_v+\eps\sum_e\mu_e(y)\qquad(y\in[0,\infty)^V).
\]

\emph{(a) $\Psi$ bounds the gain of all matchings.} Since $1+t\le\e^t$, we have $g_e\le y_u+y_v+\eps\mu_e(y)$ for each edge $e=uv$. Summing over $M$ gives $\sum_{e\in M}g_e\le\Psi(y)$ for all $y\ge0$.

\emph{(b) The increments of the prices are small on average.} The partial derivative of $\Psi$ with respect to $y_v$ is $1-\ell_v(y)$. We claim that for $y,y'\in[0,\infty)^V$
\begin{equation}\label{eq:taylor}
   \Psi(y')\le\Psi(y)+\sum_v(1-\ell_v(y))(y'_v-y_v)+\frac\Lambda2\sum_v(y'_v-y_v)^2 .
\end{equation}
Indeed, the exponents in~\eqref{eq:mu} are at most $\lambda/\eps$ for all prices in question, so the second order term in the Taylor expansion of $\mu_e$ is at most $\frac12\e^{\lambda/\eps}(h_u+h_v)^2/\eps^2$ with $h=y'-y$, and $\sum_{uv}(h_u+h_v)^2\le2b\sum_vh_v^2$. Multiplying by $\eps$ gives the constant $b\,\e^{\lambda/\eps}/\eps=\Lambda/2$.

Apply~\eqref{eq:taylor} with $y=y^t$ and $y'=y^{t+1}$. As $y^{t+1}_v$ is the projection of $y^t_v-(1-\ell_v(y^t))/\Lambda$ on an interval that contains $y^t_v$, we have
\[
   (1-\ell_v(y^t))(y^{t+1}_v-y^t_v)\le-\Lambda(y^{t+1}_v-y^t_v)^2 .
\]
With $\Gamma^t_v=\Lambda|y^{t+1}_v-y^t_v|$ this gives $\Psi(y^{t+1})\le\Psi(y^t)-\frac1{2\Lambda}\sum_v(\Gamma^t_v)^2$. Now $\Psi\ge0$, and $\Psi(y^0)\le|V|(Y+\eps b)$ because $\mu_e(y^0)\le1$. Therefore
\begin{equation}\label{eq:sumgrad}
   \sum_{t=0}^{\kappa-1}\sum_v(\Gamma^t_v)^2\le2\Lambda(Y+\eps b)|V| .
\end{equation}

\emph{(c) If the increments are small, then $m^t$ is nearly optimal.} Fix $t$ and write $y=y^t$, $\ell_v=\ell_v(y^t)$, $\Gamma_v=\Gamma^t_v$. We claim that for every vertex
\begin{equation}\label{eq:key}
   (\ell_v-1)_+\le\Gamma_v\qquad\text{and}\qquad y_v(1-\ell_v)\le(Y+1)\Gamma_v .
\end{equation}
Suppose first that $\ell_v>1$. The price wants to go up, and we check that it does not hit the bound $Y$. Since all prices are nonnegative, $1<\ell_v\le b\,\e^{(\lambda-y_v)/\eps}$, hence $y_v<\lambda+\eps\log b\le\lambda+\eps(b-1)$. The proposed increment is at most $b\,\e^{\lambda/\eps}/\Lambda=\eps/2$. So the new price is less than $Y$, and $\Gamma_v=\ell_v-1$. The second inequality is clear, its left side being negative or zero. Now let $\ell_v\le1$. The first inequality is clear. If the new price is $y_v-(1-\ell_v)/\Lambda$, then $\Gamma_v=1-\ell_v$ and the second inequality follows from $y_v\le Y$. Otherwise the new price is $0$, so that $\Gamma_v=\Lambda y_v\ge y_v\ge y_v(1-\ell_v)$, since $\Lambda\ge1$.

By~\eqref{eq:mu}, $g_e=y_u+y_v+\eps\log\mu_e$ with $\mu_e=\mu_e(y)$, hence $\sum_eg_e\mu_e=\sum_vy_v\ell_v+\eps\sum_e\mu_e\log\mu_e$ and
\[
   \Psi(y)-\sum_eg_e\mu_e=\sum_vy_v(1-\ell_v)+\eps\sum_e\mu_e(1-\log\mu_e)\le(Y+1)\sum_v\Gamma_v+\frac{\eps b|V|}2 .
\]
We used $\tau(1-\log\tau)\le1$ for $\tau>0$ and the fact that there are at most $b|V|/2$ edges. Finally we pass from $\mu_e$ to $m^t_e$. With $\rho_v=1-1/\max\{1,\ell_v\}$ we have $\mu_e-m^t_e\le\mu_e(\rho_u+\rho_v)$, and $\ell_v\rho_v=(\ell_v-1)_+$. As $0\le g_e\le\lambda$,
\[
   \sum_eg_e(\mu_e-m^t_e)\le\lambda\sum_v\ell_v\rho_v=\lambda\sum_v(\ell_v-1)_+\le\lambda\sum_v\Gamma_v .
\]
Together with (a) we obtain, for every matching $M$ and every $t$,
\begin{equation}\label{eq:round}
   \sum_{e\in M}g_e\le\Psi(y^t)\le\sum_eg_em^t_e+(Y+1+\lambda)\sum_v\Gamma^t_v+\frac{\eps b|V|}2 .
\end{equation}

\emph{(d) Averaging.} By the Cauchy--Schwarz inequality and~\eqref{eq:sumgrad},
\[
   \frac1\kappa\sum_{t<\kappa}\sum_v\Gamma^t_v\le\frac1\kappa\bigl(\kappa|V|\cdot2\Lambda(Y+\eps b)|V|\bigr)^{1/2}=|V|\sqrt{\frac{2\Lambda(Y+\eps b)}\kappa}.
\]
Average~\eqref{eq:round} over $t=0,\dots,\kappa-1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:rule}]
\emph{(1) Near-optimality.} The expected number of open edges is
\begin{equation}\label{eq:open}
   \sum_{e\in E}F(\lambda x_e^{1/s})=\lambda^sn+o(n),\qquad\text{and more precisely}\qquad\sum_{e\in E}\bigl|F(\lambda x_e^{1/s})-\lambda^sx_e\bigr|=o(n).
\end{equation}
To see this, let $\rho>0$. By~\eqref{eq:near} the ratio $F(\lambda x^{1/s})/x$ tends to $\lambda^s$ as $x\to0$ and is bounded for $0<x\le1$, and the total weight of the edges with $x_e>\rho$ is at most $\sum_ex_e^2/\rho=n\,a(x)/\rho=o(n)$. Let $n\to\infty$ and then $\rho\to0$.

By Markov's inequality the expected number of vertices with more than $b$ open edges is at most $(\lambda^s+o(1))n/b$ on each side. Take a matching of open edges that maximizes the total gain, and remove from it the edges at these vertices. A left vertex with at most $b$ open edges proposes them, and a right vertex with at most $b$ open edges accepts all proposals, so what remains is contained in the retained graph. At most one edge, of gain at most $\lambda$, has been lost at each of the removed vertices. The expected loss is at most $2\lambda(\lambda^s+o(1))n/b$, which is less than $\eta n/2$ for all large $n$ if $b\ge8\lambda^{s+1}/\eta$.

Next let $\eps=\min\{1,\eta/(4b)\}$, and choose $\kappa$ so large that the first term of $\varrho$ in Lemma~\ref{lem:descent} is at most $\eta/8$. Then $\varrho\le\eta/4$. The lemma, applied to the retained graph with its $2n$ vertices, shows that the total gain of $m$ is at least that of any matching in the retained graph minus $\eta n/2$. So the expected total gain of $m$ is at least $\E[\lambda n-C_\lambda]-\eta n$ for all large $n$, and (1) follows from~\eqref{eq:gain}.

\emph{(2) Stability.} Change the costs at one vertex $i\in L$. Let $J$ be the set of right vertices to which $i$ proposes before or after the change, and let $\mathcal D$ consist of $i$, of $J$, and of all vertices joined to a vertex of $J$ by an edge that is retained before or after the change. Then $|J|\le2b$ and $|\mathcal D|\le1+2b+4b^2$. A vertex outside $\mathcal D$ has the same retained edges, with the same costs, before and after: a right vertex outside $J$ receives the same proposals; a left vertex $v\ne i$ makes the same proposals, and the answer can change only at a vertex $j\in J$, in which case $vj$ is retained once and $v\in\mathcal D$.

Let $\mathcal D_t$ be the set of vertices at distance at most $t$ from $\mathcal D$ in the union of the two retained graphs. By induction on $t$ the price $y^t_v$ is the same before and after the change for $v\notin\mathcal D_t$. So $m_e$ can change only if $e$ has an end in $\mathcal D_{\kappa+1}$. The degrees in the union are at most $2b$, hence $|\mathcal D_{\kappa+1}|\le(1+2b+4b^2)(2b+1)^{\kappa+1}$. The edges at one vertex contribute at most $2$ to $\sum_e|m_e-m'_e|$, and we can take $\Delta=2(1+2b+4b^2)(2b+1)^{\kappa+1}$.

\emph{(3) Locality.} The value $m_e$ depends on the prices in the rounds $t<\kappa$ at vertices at distance at most $1$ from $e$, hence on the retained edges with ends at distance at most $\kappa$. To know whether an edge is retained it is enough to know the open edges with ends at most two steps further. So (3) holds with $r=\kappa+3$.
\end{proof}

\subsection{Regular graphs of the same degree}\label{ss:samedegree}
Let now $G$ be a simple $d$-regular bipartite graph on $n+n$ vertices, and $x_e=1/d$ on its edges. The costs $W_e=d^{1/s}Z_e$ are then independent and identically distributed. We show that the marginals $\E m_e$ of the fractional matching are nearly the same for all edges of $G$ and for all graphs of the given degree. In particular they are the same as for the complete graph $K_{d,d}$.

The reason is as follows. An edge is open with probability $p=F(\lambda d^{-1/s})$, which is of order $1/d$, so the part of the open graph that can be reached from $e$ in $r$ steps has a bounded expected size. Suppose we explore it starting from $e$. Whenever we enter a new vertex we find $d-1$ edges that we have not seen before, with fresh independent costs. This is the same in every $d$-regular graph, as long as the exploration does not come back to a vertex already visited. A return requires one more open edge, to a prescribed vertex, and this costs a factor $1/d$.

\begin{lemma}\label{lem:marginals}
Let $\lambda,\eta>0$, and let $m$ be the fractional matching of Proposition~\ref{prop:rule}. There are numbers $\alpha_d\in[0,1]$ and $\beta_d\ge0$, for $d\ge1$, and a constant $C$, all depending only on $\lambda$, $\eta$ and the law of $Z$, such that for all $n\ge d\ge1$ and every simple $d$-regular bipartite graph on $n+n$ vertices, with $x_e=1/d$,
\begin{equation}\label{eq:marginals}
   \sum_{e\in E}\Bigl|\E m_e-\frac{\alpha_d}d\Bigr|\le\frac{Cn}d\qquad\text{and}\qquad\bigl|\E[Wm]-\beta_dn\bigr|\le\frac{Cn}d .
\end{equation}
\end{lemma}

\begin{proof}
There is a constant $A\ge1$ with $F(t)\le At^s$ for all $t\ge0$. So $p\le\Lambda_0/d$ with $\Lambda_0=A\lambda^s$. For exponential costs of mean one, $p\le\lambda/d$. In this proof $C$ denotes constants that depend only on $\lambda$, $\eta$ and the law of $Z$.

\emph{The tree.} Let $T$ be the tree obtained from one edge, the \emph{root edge}, by giving $d-1$ children to each of its ends, $d-1$ children to each of these, and so on, down to distance $r$ from the root edge. One end of the root edge is a left vertex, the other one a right vertex, and the sides alternate along $T$. Give the edges of $T$ independent costs with the law of $d^{1/s}Z$, and apply the rule to $T$. Let $m_T$ be the value on the root edge, and let $\tau=\E m_T$ and $\tau'=\E[W_{\mathrm{root}}m_T]$, where $W_{\mathrm{root}}$ is the cost of the root edge. These numbers depend on $d$, but not on $G$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.62cm,font=\small,
  hit/.style={circle,fill=black,inner sep=1.4pt},
  miss/.style={circle,draw=black!50,fill=white,inner sep=1.2pt},
  opn/.style={blue!60!black,line width=1pt},
  cls/.style={dashed,black!45,line width=.5pt}]
\node[hit,label=below:{$i$}] (i) at (0,0) {};
\node[hit,label=below:{$j$}] (j) at (1.6,0) {};
\draw[opn] (i)--(j);
\foreach \y/\n/\s in {1.5/a1/hit,.5/a2/miss,-.5/a3/miss,-1.5/a4/hit} \node[\s] (\n) at (-1.7,\y) {};
\draw[opn] (i)--(a1); \draw[opn] (i)--(a4); \draw[cls] (i)--(a2); \draw[cls] (i)--(a3);
\foreach \y/\n/\s in {1.5/b1/miss,.5/b2/hit,-.5/b3/miss,-1.5/b4/miss} \node[\s] (\n) at (3.3,\y) {};
\draw[opn] (j)--(b2); \draw[cls] (j)--(b1); \draw[cls] (j)--(b3); \draw[cls] (j)--(b4);
\foreach \y/\n/\s in {2.4/c1/miss,1.8/c2/hit,1.2/c3/miss,.6/c4/miss} \node[\s] (\n) at (-3.4,\y) {};
\draw[opn] (a1)--(c2); \draw[cls] (a1)--(c1); \draw[cls] (a1)--(c3); \draw[cls] (a1)--(c4);
\foreach \y/\n/\s in {-.6/d1/miss,-1.2/d2/miss,-1.8/d3/miss,-2.4/d4/miss} \node[\s] (\n) at (-3.4,\y) {};
\foreach \k in {1,2,3,4} \draw[cls] (a4)--(d\k);
\foreach \y/\n/\s in {1.4/e1/hit,.8/e2/miss,.2/e3/miss,-.4/e4/miss} \node[\s] (\n) at (5,\y) {};
\draw[opn] (b2)--(e1); \draw[cls] (b2)--(e2); \draw[cls] (b2)--(e3); \draw[cls] (b2)--(e4);
\end{tikzpicture}
\caption{The tree $T$ for $d=5$, up to distance $2$ from the root edge $ij$. Solid edges are open, and black vertices are reached. Costs are read from the graph along the edges that leave a reached vertex. If two black vertices lie over the same vertex of $G$, there is a collision.}\label{fig:tree}
\end{figure}

\emph{The map to $G$.} Fix an edge $e=ij$ of $G$. We map the vertices of $T$ to vertices of $G$ by a map $\varphi$. The ends of the root edge go to $i$ and $j$. If $\varphi$ is defined at a vertex $x$ and at the neighbour $x^-$ of $x$ on the side of the root edge (the other end, if $x$ is an end of the root edge), then the $d-1$ children of $x$ are mapped bijectively to the $d-1$ neighbours of $\varphi(x)$ other than $\varphi(x^-)$. Thus $\varphi$ maps edges to edges, and the neighbours of each vertex of $T$ have different images.

We say that a vertex of $T$ is \emph{reached} if all edges on the path to it are open, starting with the root edge and including it (Figure~\ref{fig:tree}).

\emph{Reading the costs.} We now construct the costs on $T$ from the costs on $G$. Go through the edges of $T$ in the order of their distance from the root edge, beginning with the root edge itself. Let $f=xy$ be the current edge, $y$ being the child of $x$. If $x$ is reached, and if the edge $\varphi(f)$ of $G$ has not been read before, then read it: $f$ gets the cost $W_{\varphi(f)}$. Otherwise $f$ gets a new cost, independent of everything else and with the same law. The root edge gets the cost $W_e$. Which edge of $G$ is read next is determined by the costs already found, and no edge is read twice. Hence the costs on $T$ obtained in this way are independent with the law of $d^{1/s}Z$, as required.

\emph{Collisions.} We say that there is a \emph{collision} if two different reached vertices of $T$ have the same image. We claim that $m_e=m_T$ if there is no collision.

If $e$ is closed, both values are zero. Suppose that $e$ is open and that there is no collision. Let $f=xy$ be an edge of $T$, $y$ a child of $x$, with $x$ reached. We show that the costs of $f$ and of $\varphi(f)$ are equal or that both are larger than $\lambda$. This is clear if $f$ has read $\varphi(f)$. Otherwise $\varphi(f)$ was read by an earlier edge $f'=x'y'$ of $T$, whose upper end $x'$ is reached (if $f'$ is the root edge, both ends are reached). Assume that $f$ or $\varphi(f)$ is open. In the first case $y$ is reached, in the second case $y'$ is reached. The ends of $f$ and $f'$ have the same two images, and at least three of these four ends are reached. So a reached end of $f$ and a reached end of $f'$ have the same image. As there is no collision, they are the same vertex $z$. The other ends of $f$ and $f'$ are then two different neighbours of $z$ with the same image, which is impossible.

Consequently, for each reached vertex $x$ at distance less than $r$ from the root edge, $\varphi$ maps the open edges of $T$ at $x$ bijectively to the open edges of $G$ at $\varphi(x)$, and it preserves their costs. Since $\varphi$ is injective on the reached vertices, the open edges of $T$ connected to the root edge and those of $G$ connected to $e$ form isomorphic configurations, as far as vertices at distance less than $r$ are concerned. By Proposition~\ref{prop:rule}(3), $m_e=m_T$.

\emph{Collisions are rare.} Write $|x|$ for the distance of a vertex $x$ of $T$ from the root edge. Suppose that $x\ne x'$ are reached, $\varphi(x)=\varphi(x')$ and $|x|\ge|x'|$. Then $|x|\ge1$, because the ends of the root edge have different images. Let $z=x^-$ be the parent of $x$. The edge $zx$ is not on the path to $z$, and not on the path to $x'$ either, since $|x'|\le|x|$ and $x'\ne x$. Given $z$ and $x'$ there is at most one child $x$ of $z$ with $\varphi(x)=\varphi(x')$, and the edge $zx$ is open with probability $p$, independently of whether $z$ and $x'$ are reached. Therefore
\[
   \PP(\text{collision})\le p\sum_{z,x'}\PP(z\text{ and }x'\text{ are reached})=p\,\E[N^2],
\]
where $N$ is the number of reached vertices. If the root edge is closed, then $N=0$. If it is open, then $N$ is the number of vertices, up to generation $r$, of two independent branching processes in which every vertex has a binomial number of children with parameters $d-1$ and $p$. The mean number of children is at most $\Lambda_0$. If $N_k$ is the size of generation $k$ of one of the processes, then $\E N_k\le\Lambda_0^k$ and $\E N_{k+1}^2\le\Lambda_0\,\E N_k+\Lambda_0^2\,\E N_k^2$, so the second moments are bounded in terms of $\Lambda_0$ and $r$ only. As the root edge is open with probability $p$, we get $\E[N^2]\le Cp$ and
\begin{equation}\label{eq:collision}
   \PP(\text{collision})\le Cp^2\le\frac C{d^2}.
\end{equation}

\emph{Conclusion.} The numbers $m_e$ and $m_T$ lie in $[0,1]$, they vanish if $W_e>\lambda$, and they are equal if there is no collision. So $|\E m_e-\tau|\le C/d^2$ and $|\E[W_em_e]-\tau'|\le\lambda C/d^2$. There are $nd$ edges, and adding these bounds gives~\eqref{eq:marginals} with $d\tau$ in place of $\alpha_d$, and with $\beta_d=d\tau'$. Since $\sum_e\E m_e\le n$, we have $d\tau\le1+C/d$. So we may replace $d\tau$ by $\alpha_d=\min\{1,d\tau\}$, at the price of an additional error $Cn/d$.
\end{proof}

We do not claim that $\alpha_d$ and $\beta_d$ converge as $d\to\infty$. This is true, and it will be shown in Section~\ref{ss:poisson}, but it is not needed for Theorem~\ref{thm:main}: it suffices that these numbers are the same for $G$ and for $K_{d,d}$.

\begin{corollary}\label{cor:samedegree}
Let $\lambda>0$. Consider a sequence of simple $d$-regular bipartite graphs $G$ on $n+n$ vertices with $d\to\infty$, and let $C_\lambda(G)$ be the value~\eqref{eq:Clambda} for $x_e=1/d$. Then
\[
   \frac1n\,\E\,C_\lambda(G)-\frac1d\,\E\,C_\lambda(K_{d,d})\longrightarrow0 .
\]
\end{corollary}

\begin{proof}
Let $\eta>0$, and let $m$ be the fractional matching of Proposition~\ref{prop:rule}. By Lemma~\ref{lem:marginals}, $\frac1n\E[Wm+\lambda(n-|m|)]$ differs from $\beta_d+\lambda(1-\alpha_d)$ by at most $(1+\lambda)C/d$. By Proposition~\ref{prop:rule}(1) and since $C_\lambda\le Wm+\lambda(n-|m|)$, it follows that $\frac1n\E\,C_\lambda(G)$ lies between $\beta_d+\lambda(1-\alpha_d)-\eta-(1+\lambda)C/d$ and $\beta_d+\lambda(1-\alpha_d)+(1+\lambda)C/d$ for all large $d$. The same holds for $K_{d,d}$, which is a simple $d$-regular bipartite graph with $d$ vertices on each side. So the difference is at most $\eta+2(1+\lambda)C/d$, and $\eta$ is arbitrary.
\end{proof}

\subsection{Concentration}
\begin{lemma}\label{lem:conc}
For every doubly stochastic matrix and all $\lambda,\eps>0$, $\PP(|C_\lambda-\E\,C_\lambda|\ge\eps n)\le2\e^{-2\eps^2n/\lambda^2}$.
\end{lemma}

\begin{proof}
If the costs at one vertex of $L$ change, then $C_\lambda$ changes by at most $\lambda$: starting from an optimal matching for the old costs, remove the edge at this vertex, if there is one, and pay $\lambda$. The costs at the $n$ vertices of $L$ are independent, so the claim is the bounded differences inequality~\cite{McD89}.
\end{proof}

\subsection{A law of large numbers for all prices at once}
For $T>0$ let $\clip_T(t)=\max(-T,\min(T,t))$, applied to each coordinate of a vector. For a map $\pi:L\cup R\to L\cup R$ let
\[
   \tests_\pi(T)=\bigl\{\clip_T(\grad(f\circ\pi)):f\in\R^{L\cup R}\bigr\}\subset[-T,T]^E .
\]
An element of this set is determined by the values of $f$ on $\im\pi$. The next lemma allows these values to be chosen after all the costs have been seen. It is stated for sequences for which the marginals of $m$ are nearly proportional to the weights, that is,
\begin{equation}\label{eq:limitconst}
   \sum_{e\in E}|\E m_e-\alpha x_e|=o(n)\qquad\text{for some }\alpha\in[0,1]\text{ that may depend on the index of the sequence.}
\end{equation}
For regular graphs with $x_e=1/d$ and $d\to\infty$ this holds by Lemma~\ref{lem:marginals}, with $\alpha=\alpha_d$. In Section~\ref{ss:poisson} we show that it holds for all diffuse sequences.

\begin{lemma}\label{lem:tests}
Let $\lambda,\eta,T,u>0$, let $m$ be the fractional matching of Proposition~\ref{prop:rule}, and consider a diffuse sequence for which~\eqref{eq:limitconst} holds. Let $k_n=o(n)$. There is $c'>0$ such that for all large $n$ and all maps $\pi$ with $|\im\pi|\le k_n$,
\[
   \PP\Bigl(\sup_{q\in\tests_\pi(T)}\Bigl|\sum_{e\in E}(m_e-\alpha x_e)q_e\Bigr|>un\Bigr)\le\e^{-c'n}.
\]
\end{lemma}

\begin{proof}
By~\eqref{eq:limitconst}, replacing $\alpha x_e$ by $\E m_e$ changes the sum by at most $T\sum_e|\E m_e-\alpha x_e|=o(n)$. So we have to bound $\Sigma=\sup_q|\sum_e(m_e-\E m_e)q_e|$. By Proposition~\ref{prop:rule}(2), $\Sigma$ changes by at most $T\Delta$ if the costs at one vertex of $L$ are changed. By the bounded differences inequality it suffices to show that $\E\Sigma=o(n)$, uniformly in $\pi$.

\emph{Symmetrization.} Let $W'$ be an independent copy of the costs $W$. By Jensen's inequality
\[
   \E\Sigma\le\E\sup_q\Bigl|\sum_e\bigl(m_e(W)-m_e(W')\bigr)q_e\Bigr| .
\]
For each vertex $i\in L$ independently, exchange with probability $1/2$ the costs at $i$ in $W$ and in $W'$. The joint law does not change. We now condition on the unordered data, that is, on the original pair $(W,W')$, and use only the randomness of the exchanges.

Let $A\subset E$ be the set of edges that are open for $W$ or for $W'$. This set is not affected by the exchanges, and it always contains the supports of both matchings. The number of open edges is a sum of independent indicators with mean $\lambda^sn+o(n)$, so $|A|\le3\lambda^sn$ with probability tending to one.

For a fixed $q$, the sum $\sum_e(m_e(W)-m_e(W'))q_e$ after the exchanges has conditional mean zero: performing in addition all $n$ exchanges changes its sign and does not affect the law of the exchanges. A single exchange changes it by at most $2T\Delta$. By the bounded differences inequality, the probability that its absolute value exceeds $\eps n$ is at most $2\exp(-\eps^2n/(2T^2\Delta^2))$.

\emph{Counting patterns.} Let $\gamma>0$, and choose points $-T=t_0<t_1<\dots<t_N=T$ with consecutive differences at most $\gamma$, $N\le1+2T/\gamma$. The pattern of $f$ records, for every $e=ij\in A$ and every $l$, whether $f_{\pi(i)}-f_{\pi(j)}$ is less than, equal to or greater than $t_l$. If $f$ and $f'$ have the same pattern, the corresponding vectors $q$ and $q'$ differ by at most $\gamma$ on $A$. As $|m(W)|\le n$ and $|m(W')|\le n$, the two sums differ by at most $2\gamma n$.

Patterns correspond to faces, of all dimensions, of an arrangement of at most $(N+1)|A|$ affine hyperplanes in the space $\R^{\im\pi}$. An arrangement of $h$ hyperplanes in dimension $k$ has at most
\begin{equation}\label{eq:faces}
   \sum_{j=0}^k2^j\binom hj
\end{equation}
faces. This is proved by induction on $h$. When a hyperplane is added, every old face that it cuts is replaced by three faces, one on each side and one inside the new hyperplane. The latter are different faces of the arrangement induced on the new hyperplane, which has dimension $k-1$ and at most $h-1$ members. So the numbers satisfy $\phi(h,k)\le\phi(h-1,k)+2\phi(h-1,k-1)$, and~\eqref{eq:faces} satisfies the same recursion with equality. For $k\le k_n=o(n)$ and $h=O(n)$, the logarithm of~\eqref{eq:faces} is $o(n)$.

When $|A|\le3\lambda^sn$, choose one representative for each pattern. This choice depends only on $(W,W')$ and not on the exchanges. There are $\e^{o(n)}$ representatives, so by the union bound all the corresponding sums are at most $\eps n$ in absolute value, except with conditional probability $\e^{-c'n}$. Then the supremum over all $q$ is at most $(\eps+2\gamma)n$. In the exceptional cases it is at most $2Tn$. Hence $\E\Sigma\le(\eps+2\gamma+o(1))n$, where the error term depends on $\pi$ only through $k_n$. As $\eps$ and $\gamma$ are arbitrary, $\E\Sigma=o(n)$.
\end{proof}

%% file: sections/05-comparison.tex
\section{Comparison with perfect matchings}\label{sec:comparison}

We now prove that $C_\lambda$ is close to $C_\infty$ when $\lambda$ is large, and deduce Theorem~\ref{thm:main}. The comparison itself applies, for any $s>0$, to every diffuse sequence with the following two properties: it has controlled prices, and~\eqref{eq:limitconst} holds for all $\lambda,\eta>0$. For regular graphs with $d\to\infty$, $x_e=1/d$, $s\ge1$ and the tail bound~\eqref{eq:tail}, both have been proved, in Proposition~\ref{prop:controlled} and Lemma~\ref{lem:marginals}.

\subsection{The comparison}

\begin{proposition}\label{prop:comparison}
Consider a diffuse sequence with controlled prices for which~\eqref{eq:limitconst} holds for all $\lambda,\eta>0$, and let $0<u<1$. There is $\lambda_0$ such that the following holds for all $\lambda\ge\lambda_0$ and $0<\eta\le u$. Let $m$ be the fractional matching of Proposition~\ref{prop:rule} for $\lambda$ and $\eta$. Then, with probability $1-o(1)$,
\begin{equation}\label{eq:squeeze}
   C_\lambda\le C_\infty\le Wm+\lambda(n-|m|)+4un .
\end{equation}
If the prices are exponentially controlled, the exceptional probability is at most $\e^{-c'n}$ for all large $n$.
\end{proposition}

Before the proof, we explain the decomposition on which it is based. Let $f$ be the optimal prices. We want to compare $\sum_em_e(\grad f)_e$, which is at most $Wm$, with $\sum_ex_e(\grad f)_e=C_\infty$. We move the price of each vertex $v$ to the price of its centre $\pi(v)$, and treat the change $f_v-f_{\pi(v)}$ according to its size.
\begin{itemize}
\item \emph{Small changes}, of size at most $K$, are kept as a separate term. This term is the same for $m$ and for $x$, except at the vertices that $m$ leaves uncovered. There it costs at most $K$, which is less than the penalty $\lambda$.
\item \emph{Large changes}, of size more than $K$, occur at few vertices, because the total change is $O(n)$. We do not move the prices of these vertices. We need slightly more, namely that $K$ times their number is a small multiple of $n$. This holds for at least one $K$ in a long geometric progression.
\item What remains are the \emph{prices at the centres}. Here Lemma~\ref{lem:tests} applies, which is a law of large numbers for all such prices at once. It is stated for bounded differences, so we truncate at $4K$. By~\eqref{eq:C2} the truncation loses little.
\end{itemize}

\begin{proof}
The constants are chosen in the order
\[
   u\ \to\ B\ \to\ H\ \to\ J_0\ \to\ K_*\ \to\ \lambda\ \to\ (\eta,\Delta)\ \to\ n .
\]
Let $B$ and $H=H(u)$ be as in Definition~\ref{def:controlled}; we may assume $B,H\ge1$. Put $A=16B$, take an integer $J_0\ge64A/u$, and let
\[
   \Kset=\{2^jH:0\le j<J_0\},\qquad K_*=\max\Kset .
\]

\emph{Choice of $\lambda$.} We need $\lambda\ge2K_*$ and $4K_*(1-\alpha)\le u$ for all large $n$. The number $\alpha$ in~\eqref{eq:limitconst} depends on $\lambda$, $\eta$ and the index of the sequence, but $1-\alpha$ is at most of order $1/\lambda$. Indeed, by~\eqref{eq:limitconst} and Proposition~\ref{prop:rule}(1), since $Wm\ge0$ and $\eta\le1$,
\begin{equation}\label{eq:alpha}
   \lambda(1-\alpha)n\le\E\bigl[Wm+\lambda(n-|m|)\bigr]+o(n)\le\E\,C_\lambda+\eta n+o(n)\le\E\,C_\infty+2n
\end{equation}
for all large $n$. The numbers $\E\,C_\infty/n$ are bounded, and do not depend on $\lambda$ or $\eta$. So both conditions hold for all $\lambda\ge\lambda_0$ if $\lambda_0$ is large enough.

\emph{Choice of the map $\pi$.} Let $f$ be optimal in~\eqref{eq:dual}, chosen as a function of the costs. Then $J(f)=C_\infty\ge0$, so~\eqref{eq:C1} and~\eqref{eq:C2} hold for $f$ outside the exceptional event of Definition~\ref{def:controlled}. We claim that, outside another event of probability at most $\e^{-c'n}$, there is a map $\pi$ that satisfies~\eqref{eq:good} for this $f$, that is,
\[
   |\im\pi|\le k_n,\qquad\sum_v|f_v-f_{\pi(v)}|\le An,
\]
and for which
\begin{equation}\label{eq:testK}
   \Bigl|\sum_{e\in E}(m_e-\alpha x_e)q_e\Bigr|\le un\qquad\text{for all }K\in\Kset\text{ and }q\in\tests_\pi(4K).
\end{equation}
Take $\pi$ random as in Lemma~\ref{lem:stars}, independent of the costs. Given costs for which $f$ satisfies~\eqref{eq:C1}, the map satisfies~\eqref{eq:good} with probability at least $1/2$. If no suitable map exists for these costs, then with conditional probability at least $1/2$ the random map has at most $k_n$ values and violates~\eqref{eq:testK}. But for each fixed map with at most $k_n$ values, \eqref{eq:testK} is violated with probability at most $J_0\,\e^{-c'n}$, by Lemma~\ref{lem:tests}. So the probability that~\eqref{eq:C1} holds and no suitable map exists is at most $2J_0\,\e^{-c'n}$.

From now on the costs are fixed, outside the exceptional events, and so are $f$ and $\pi$. The rest of the proof is deterministic.

\emph{Small and large changes.} Put $\omega_v=f_v-f_{\pi(v)}$, so that $\sum_v|\omega_v|\le An$. For $K\in\Kset$ let $S_K=\{v:|\omega_v|>K\}$. As $\Kset$ is a geometric progression, $\sum_{K\in\Kset}K\,\ind_{\{|\omega_v|>K\}}\le2|\omega_v|$ for each $v$, hence $\sum_{K\in\Kset}K|S_K|\le2An$. We can therefore choose $K\in\Kset$ such that $S=S_K$ satisfies
\begin{equation}\label{eq:S}
   K|S|\le\frac{2An}{J_0}\le\frac{un}{32}.
\end{equation}
Put $z_v=\omega_v$ if $v\notin S$ and $z_v=0$ if $v\in S$, and let
\[
   \phi=\grad z,\qquad\psi=\grad(f-z),\qquad q=\clip_{4K}(\psi).
\]
So $\grad f=\phi+\psi$ and $|\phi_e|\le2K$. The vector $f-z$ equals $f\circ\pi$ outside $S$. The part $\phi$ contains the changes made at individual vertices, and $\psi$ is essentially a function of the prices at the centres.

\emph{First estimate.} We have
\begin{equation}\label{eq:est1}
   \sum_em_eq_e\ge\alpha\sum_ex_eq_e-2un .
\end{equation}
Indeed, $q$ agrees with $\clip_{4K}(\grad(f\circ\pi))\in\tests_\pi(4K)$ except on edges with an end in $S$. The total weight of these edges is at most $|S|$ for $m$ and for $x$, and the two vectors differ there by at most $8K$. By~\eqref{eq:testK} and~\eqref{eq:S} the difference of the two sums in~\eqref{eq:est1} is at most $un+16K|S|\le2un$ in absolute value.

\emph{Second estimate.} We have
\begin{equation}\label{eq:est2}
   \sum_ex_e(\psi_e-q_e)\le un .
\end{equation}
Indeed $\psi_e-q_e\le\pos{\psi_e-4K}$. As $\psi=\grad f-\phi$ and $|\phi_e|\le2K$, this is at most $\pos{(\grad f)_e-2K}\le\pos{(\grad f)_e-H}$, and~\eqref{eq:C2} applies.

\emph{Third estimate.} We have
\begin{equation}\label{eq:est3}
   \sum_em_e\phi_e\ge\sum_ex_e\phi_e-2K(n-|m|).
\end{equation}
Indeed, collecting the terms that contain $z_v$ we find
\[
   \sum_em_e\phi_e-\sum_ex_e\phi_e=-\sum_{i\in L}(1-m(i))z_i+\sum_{j\in R}(1-m(j))z_j ,
\]
and $|z_v|\le K$, while $\sum_{i\in L}(1-m(i))=\sum_{j\in R}(1-m(j))=n-|m|$. This is the place where only uncovered vertices contribute.

\emph{Conclusion.} The costs are nonnegative and $f$ is feasible, so $W_e\ge\max(0,\phi_e+\psi_e)$. This implies $W_e\ge\phi_e+q_e$: if $\psi_e\ge-4K$ then $q_e\le\psi_e$, and if $\psi_e<-4K$ then $\phi_e+q_e\le2K-4K<0$. Using the three estimates, and $\sum_ex_e\phi_e+\sum_ex_e\psi_e=J(f)=C_\infty$, we get
\begin{align*}
   Wm&\ge\sum_em_e\phi_e+\sum_em_eq_e\\
     &\ge\sum_ex_e\phi_e-2K(n-|m|)+\alpha\sum_ex_eq_e-2un\\
     &=C_\infty-\sum_ex_e(\psi_e-q_e)-(1-\alpha)\sum_ex_eq_e-2K(n-|m|)-2un\\
     &\ge C_\infty-2K(n-|m|)-4K(1-\alpha)n-3un .
\end{align*}
Since $2K\le\lambda$ and $4K(1-\alpha)\le u$, the second inequality of~\eqref{eq:squeeze} follows. The first is clear.
\end{proof}

\begin{corollary}\label{cor:close}
Consider a diffuse sequence with controlled prices for which~\eqref{eq:limitconst} holds for all $\lambda,\eta>0$. For every $0<u<1$ there is $\lambda_0$ such that for each $\lambda\ge\lambda_0$, with probability $1-o(1)$,
\begin{equation}\label{eq:close}
   \E\,C_\lambda-un\le C_\lambda\le C_\infty\le\E\,C_\lambda+6un ,
\end{equation}
and $\E\,C_\lambda\le\E\,C_\infty\le\E\,C_\lambda+7un$ for all large $n$. If the prices are exponentially controlled, the exceptional probability is at most $\e^{-c'n}$ for all large $n$.
\end{corollary}

\begin{proof}
Take $\lambda_0$ from Proposition~\ref{prop:comparison}, and let $m$ be the fractional matching of Proposition~\ref{prop:rule} for $\lambda$ and $\eta=u$. The upper bound in~\eqref{eq:squeeze} involves, by~\eqref{eq:gain},
\[
   V=Wm+\lambda(n-|m|)=\lambda n-\sum_{e\in E}\pos{\lambda-W_e}m_e .
\]
We have $\E V\le\E\,C_\lambda+un$ for all large $n$. If the costs at one vertex $i\in L$ change, then the vector $m$ changes by at most $\Delta$ in total, and the factors $\pos{\lambda-W_e}\in[0,\lambda]$ change only on the edges at $i$, whose total weight in $m$ is at most one. So $V$ changes by at most $\lambda(\Delta+1)$, and the bounded differences inequality gives $\PP(V\ge\E V+un)\le\e^{-c'n}$. Together with~\eqref{eq:squeeze} this proves the last inequality in~\eqref{eq:close}. The first one holds with probability at least $1-\e^{-c'n}$ by Lemma~\ref{lem:conc}, and the second one is clear.

The probability of the exceptional event tends to zero, and the second moments of $C_\infty/n$ are bounded. By the Cauchy--Schwarz inequality the exceptional event contributes $o(n)$ to $\E\,C_\infty$. This gives the bound for the expectations.
\end{proof}

So a perfect matching costs hardly more than a matching with a large finite penalty.

\subsection{Proof of Theorem~\ref{thm:main}}
We begin with exponential costs. Uniform costs will be compared with them at the end.

\begin{proof}[Proof of Theorem~\ref{thm:main} for exponential costs]
Let $s=1$ and let the costs be exponential of mean one. Consider any sequence of simple $d$-regular bipartite graphs $G$ with $d\to\infty$. Put $x_e=1/d$ on the edges, so that $C_\infty=d\,C(G)$. We compare $G$ with $K_{d,d}$, for which $x_e=1/d$ as well and $C_\infty=d\,C(K_{d,d})$. Both sequences are diffuse. They have exponentially controlled prices by Proposition~\ref{prop:controlled}, and~\eqref{eq:limitconst} holds by Lemma~\ref{lem:marginals}.

Let $0<u<1$, and choose $\lambda$ so large that Corollary~\ref{cor:close} applies to both sequences. For all large $d$ we have the following chain of approximations.
\begin{itemize}
\item $\frac dn\,C(G)$ differs from $\frac1n\E\,C_\lambda(G)$ by at most $6u$, except with probability $\e^{-c'n}$, by Corollary~\ref{cor:close}.
\item $\frac1n\E\,C_\lambda(G)$ differs from $\frac1d\E\,C_\lambda(K_{d,d})$ by at most $u$, by Corollary~\ref{cor:samedegree}.
\item $\frac1d\E\,C_\lambda(K_{d,d})$ differs from $\E\,C(K_{d,d})$ by at most $7u$, by Corollary~\ref{cor:close}.
\item $\E\,C(K_{d,d})=H_2(d)$ differs from $\pi^2/6$ by at most $u$, by~\eqref{eq:parisi}.
\end{itemize}
Hence $|\frac dnC(G)-\frac{\pi^2}6|\le15u$, except with probability at most $\e^{-c'n}$. As $u$ is arbitrary and all moments of $\frac dnC(G)$ are bounded by Lemma~\ref{lem:exp}, we have shown that
\begin{equation}\label{eq:sequence}
   \frac dn\,C(G)\longrightarrow\frac{\pi^2}6\ \text{ in }L^p,\qquad
   \PP\Bigl(\Bigl|\frac dnC(G)-\frac{\pi^2}6\Bigr|>\eps\Bigr)\le\e^{-c_\eps n}\ \text{ for all large }n ,
\end{equation}
where $c_\eps>0$ may still depend on the sequence.

\emph{Uniformity.} Suppose that the theorem fails for some $p$ and $\eps$. Then the choice $d_0=N$ and $c=1/N$ fails for every integer $N\ge1$. This gives a sequence of simple regular bipartite graphs $G_N$, with degrees $d_N\ge N$ and $n_N$ vertices on each side, for which either the $L^p$ distance in the theorem exceeds $\eps$ or the probability of deviation exceeds $\e^{-n_N/N}$. One of the two alternatives occurs for infinitely many $N$. The first contradicts the convergence in~\eqref{eq:sequence}, and the second contradicts the exponential bound as soon as $1/N<c_\eps$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} for uniform costs]
If $Z$ is exponential of mean one, then $Z'=1-\e^{-Z}\le Z$ is uniform on $[0,1]$. Give the edges of $G$ the costs $Z_e$ and $Z'_e=1-\e^{-Z_e}$, and let $C_\lambda$ and $C'_\lambda$ be the values~\eqref{eq:Clambda} for the costs $dZ_e$ and $dZ'_e$. We claim that
\begin{equation}\label{eq:uniform}
   0\le C_\lambda-C'_\lambda\le\frac{\lambda^2n}d\qquad\text{if }d\ge2\lambda .
\end{equation}
The first inequality is clear. For the second one take an optimal matching for the costs $dZ'_e$. We may assume that $dZ'_e\le\lambda$ on its edges, so that $Z'_e\le\lambda/d\le\frac12$. As $-\log(1-t)\le t+t^2$ for $0\le t\le\frac12$, we have $dZ_e\le dZ'_e+\lambda^2/d$ on these edges, and there are at most $n$ of them.

Uniform costs satisfy~\eqref{eq:near} and~\eqref{eq:tail} with $s=1$. Proposition~\ref{prop:controlled} and Lemma~\ref{lem:marginals} apply to them as well, so we take $\lambda$ so large that Corollary~\ref{cor:close} applies to $G$ with uniform costs and to both exponential sequences. Then the first item in the chain of approximations holds for uniform costs, with $C'_\lambda$ in place of $C_\lambda$. By~\eqref{eq:uniform}, $\frac1n\E\,C'_\lambda(G)$ differs from $\frac1n\E\,C_\lambda(G)$ by at most $\lambda^2/d$. The rest of the chain and the argument for uniformity are unchanged.
\end{proof}

\begin{remark}\label{rem:where}
Regularity is used in the following places. In the local comparison, every vertex that is entered by the exploration has exactly $d-1$ further edges, whatever the graph is. In the comparison with perfect matchings, regularity gives the identity $J(f)=\sum_ex_e(\grad f)_e$, and it allows a vertex to choose its centre almost uniformly among its neighbours. The condition that $d\to\infty$ makes returns of the exploration rare and the number of centres small, and simplicity of the graph is needed for the same reasons. Expansion plays no role.
\end{remark}

%% file: sections/06-example.tex
\section{A ring of blocks, and added edges}\label{sec:example}

\subsection{An example of Frieze}
Section~1.3 of~\cite{Fri21} recalls the conjecture of~\cite{FJ17}, says that it is false, and replaces it by the following one: $\E\,C\approx n\pi^2/(6r)$ for $r$-regular bipartite graphs whose connectivity tends to infinity, and $\E\,C\lesssim\frac nr\bigl(\frac{\pi^2}6+\frac12\bigr)$ in general, with the remark that the constant $\frac12$ is best possible. The example given for this remark consists of $n/r$ copies of $K_{r,r}$ minus an edge, together with a perfect matching on the vertices of degree $r-1$ such that the copies are connected in a cycle by bridges. (We refer to version~6 of the preprint, arXiv:2004.12986v6. The passage is present in all six arXiv versions, from April~2020 to April~2026. We have not consulted the journal version, and nothing here refers to it.)

These graphs satisfy the assumptions of Theorem~\ref{thm:main}, so it is natural to compute their cost separately. No calculation is given in the preprint, so we write one out in full. It uses only the exact formula~\eqref{eq:parisi} and does not depend on the previous sections.

Let $d\ge2$ and $k\ge2$. For $i\in\Z/k\Z$ let the $i$-th block be a copy of $K_{d,d}$ with sides $L_i$ and $R_i$, from which one edge $a_ib_i$ has been removed, $a_i\in L_i$, $b_i\in R_i$. Add the \emph{links} $a_ib_{i+1}$ for all $i$. This is a simple connected $d$-regular bipartite graph with $n=kd$ vertices on each side (Figure~\ref{fig:ring}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  dot/.style={circle,fill=black,inner sep=1.3pt},
  link/.style={blue!60!black,line width=.9pt},
  gone/.style={dashed,gray,line width=.6pt}]
\foreach \i in {1,2,3,4}{
  \draw[rounded corners=3pt,fill=black!4] ({3.3*\i-1.1},-.62) rectangle ({3.3*\i+1.1},.62);
  \node[dot] (b\i) at ({3.3*\i-.85},0) {};
  \node[dot] (a\i) at ({3.3*\i+.85},0) {};
  \draw[gone] (b\i)--(a\i);
  \node[above right=-1pt and -5pt] at (b\i.north) {$b_\i$};
  \node[above left=-1pt and -5pt] at (a\i.north) {$a_\i$};
  \node at ({3.3*\i},-.38) {\footnotesize $K_{d,d}-a_\i b_\i$};
}
\draw[link] (a1)--(b2);
\draw[link] (a2)--(b3);
\draw[link] (a3)--(b4);
\draw[link,rounded corners=8pt] (a4)--(14.75,0)--(14.75,1.15)--(1.75,1.15)--(1.75,0)--(b1);
\end{tikzpicture}
\caption{The ring with $k=4$ blocks. Dashed lines are the removed edges. In a perfect matching, block $i$ uses the link at $a_i$ if and only if it uses the link at $b_i$, so either all links are used or none.}\label{fig:ring}
\end{figure}

Let the costs be independent and exponential of mean one. For each block let $A_i$ be the least cost of a perfect matching of $K_{d,d}-a_ib_i$, let $B_i$ be the least cost of a perfect matching of the block without the vertices $a_i$ and $b_i$, which is a copy of $K_{d-1,d-1}$, and let $\zeta_i$ be the cost of the link $a_ib_{i+1}$.

\needspace{7\baselineskip}
\begin{proposition}\label{prop:ring}
The least cost $C$ of a perfect matching of the ring of $k$ blocks has the following properties.
\begin{enumerate}
\item Every perfect matching contains either all the links or none of them, and therefore
\[
   C=\min\Bigl\{\sum_iA_i,\ \sum_i(B_i+\zeta_i)\Bigr\}.
\]
\item For all $d\ge2$ and $k\ge2$,
\begin{equation}\label{eq:ringupper}
   \E\,C\le\frac nd\Bigl(H_2(d-1)+\frac1{d-1}\Bigr)\le\frac nd\Bigl(\frac{\pi^2}6+\frac1{d(d-1)}\Bigr).
\end{equation}
\item $\E\,C\ge\frac nd\bigl(\frac{\pi^2}6-O(d^{-1/2})\bigr)$, uniformly in $k$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Consider a perfect matching. In block $i$, all the vertices of $L_i$ except possibly $a_i$ are matched inside the block, and so are all the vertices of $R_i$ except possibly $b_i$. The number of matched edges inside the block is therefore $d$ or $d-1$ according to whether $a_i$ uses its link or not, and also according to whether $b_i$ uses its link or not. So $a_i$ uses its link $a_ib_{i+1}$ if and only if $b_i$ uses its link $a_{i-1}b_i$. Going once around the ring, we see that all links are used or none. In the second case the least cost is $\sum_iA_i$; in the first case it is $\sum_i(B_i+\zeta_i)$.

(2) By (1), $C\le\sum_iA_i$. To bound $\E A_i$, match $a_i$ with its cheapest neighbour in the block. This is the minimum of $d-1$ independent exponential variables and costs $1/(d-1)$ on average. The choice depends only on the costs at $a_i$. The remaining $d-1$ vertices of $L_i$ and the remaining $d-1$ vertices of $R_i$ span a complete bipartite graph, because the missing edge is incident to $a_i$, and its costs are independent of the choice made. By~\eqref{eq:parisi} its best perfect matching costs $H_2(d-1)$ on average. Hence $\E A_i\le H_2(d-1)+\frac1{d-1}$, and there are $k=n/d$ blocks. For the second inequality in~\eqref{eq:ringupper} use
\[
   H_2(d-1)=\frac{\pi^2}6-\sum_{j\ge d}\frac1{j^2}\le\frac{\pi^2}6-\int_d^\infty\frac{\dif y}{y^2}=\frac{\pi^2}6-\frac1d .
\]

(3) Add to every block an edge $a_ib_i$ with an independent exponential cost, and let $A'_i\le A_i$ be the least cost of a perfect matching of the completed block. By~\eqref{eq:parisi}, $\E A'_i=H_2(d)\ge\frac{\pi^2}6-\frac1d$. By (1), $C\ge\sum_i\min(A'_i,B_i)$. Start from the best matching of the block without $a_i$ and $b_i$. It has $d-1$ edges. For any edge $yz$ of it, $y\in L_i$, we get a perfect matching of the completed block by replacing $yz$ with $a_iz$ and $yb_i$. Hence $A'_i\le B_i+M_i$, where $M_i$ is the least of the $d-1$ sums obtained by adding the costs of $a_iz$ and $yb_i$. These costs are independent of the matching we started from, so $M_i$ is the minimum of $d-1$ independent variables with $\PP(\,\cdot>t)=(1+t)\e^{-t}$. Since $(1+t)\e^{-t}\le\e^{-t^2/6}$ for $0\le t\le1$ and $(1+t)\e^{-t}\le\e^{-t/6}$ for $t\ge1$,
\[
   \E M_i=\int_0^\infty\bigl((1+t)\e^{-t}\bigr)^{d-1}\dif t=O(d^{-1/2}).
\]
Finally $\min(A'_i,B_i)\ge A'_i-M_i$, and it remains to take expectations and add.
\end{proof}

So $\E\,C=\frac nd\bigl(\frac{\pi^2}6+O(d^{-1/2})\bigr)$ for the ring, uniformly in $k$, and with this reading of the construction the example is compatible with the conjecture. By~\eqref{eq:ringupper} the term added to $\frac{\pi^2}6$ is at most $\frac1{d(d-1)}$. Part~(1) was also checked by a computer enumeration of all perfect matchings for $(d,k)=(2,2),(2,3),(2,4),(3,2)$; the program \texttt{ring\_check.py} is distributed with the paper. The formal theorem of Section~\ref{sec:formal} applies to the ring as to every other simple regular graph: it has been checked in Lean that the ring is $d$-regular and that $\frac dn\,\E\,C\to\frac{\pi^2}6$ as $d\to\infty$, uniformly in $k$. The same upper bound holds for uniform costs, because $1-\e^{-Z}$ is uniform on $[0,1]$ when $Z$ is exponential of mean one, and $1-\e^{-Z}\le Z$.

The number of links, $n/d$, is of the same order as the main term, so they would matter if they had to be used: the cheapest perfect matching that contains all of them costs $\frac nd(H_2(d-1)+1)$ on average. This is what happens for minimum spanning trees. Section~1.1 of the same preprint contains the analogous example with $K_r$ in place of $K_{r,r}$ and uniform costs; a spanning tree has to use all the links except one, and they add about $\frac n{2r}$ to the cost. A perfect matching of the bipartite ring, on the other hand, can do without the links. The argument in~(1) uses only that the two vertices of degree $d-1$ in a block lie on opposite sides of the block, so it does not depend on the way in which the links are arranged, as long as they join the blocks in a cycle. Compulsory links do occur in other graphs. They are studied in Section~\ref{sec:threshold}, where we see that for exponential costs their effect disappears as $d\to\infty$.

For $r\to\infty$, Theorem~\ref{thm:main} implies both asymptotic statements proposed in~\cite{Fri21}, the second one without the additional constant.

\subsection{Adding edges}
The main subject of~\cite{Fri21} is the effect of adding a small number of random edges to a dense regular graph. For matchings, Theorem~3 of the preprint gives the limit $\pi^2/(6\alpha)$ for $\alpha n$-regular bipartite graphs, pseudo-random in the sense recalled in the introduction, to which $m$ random edges are added, where $m/n^{49/25}\to\infty$ and $m=o(n^2)$. It is conjectured there that pseudo-randomness is not needed when $m=o(n^2)$ grows fast enough. The following consequence of our results proves this for every $m=o(n^2)$, including $m=0$.

\begin{corollary}\label{cor:added}
Consider a sequence of simple $d$-regular bipartite graphs $G$ on $n+n$ vertices with $d\to\infty$. Let $G^+$ be obtained from $G$ by adding at most $m=o(nd)$ edges between the two sides, where the added edges may be random and may depend on the costs of the edges of $G$. Let the costs of all edges be exponential of mean one, those of the added edges being independent of each other, of the costs in $G$ and of the choice of the added edges. Then $\frac dn\,C(G^+)\to\frac{\pi^2}6$ in $L^p$ for every $p<\infty$. In particular, if $d/n\to\alpha>0$ and $m=o(n^2)$, then $\E\,C(G^+)\to\pi^2/(6\alpha)$.
\end{corollary}

\begin{proof}
Clearly $C(G^+)\le C(G)$, so by Theorem~\ref{thm:main} it suffices to prove the lower bound in probability. Multiply all costs by $d$, and let $C_\lambda$ and $C_\infty=d\,C(G)$ be defined as before for the graph $G$, with $x_e=1/d$. Let $N_\lambda$ be the number of added edges whose multiplied cost is at most $\lambda$. Take an optimal perfect matching of $G^+$ and remove the added edges from it. Each of them is replaced by a penalty $\lambda$, which is a loss only for the edges counted in $N_\lambda$. Hence
\[
   C_\lambda\le d\,C(G^+)+\lambda N_\lambda .
\]
An added edge is counted in $N_\lambda$ with probability at most $\lambda/d$, so $\E N_\lambda\le\lambda m/d=o(n)$ for each fixed $\lambda$. Let $0<u<1$ and let $\lambda$ be as in Corollary~\ref{cor:close}. Then $C_\lambda\ge C_\infty-7un$ with probability tending to one. Therefore $\frac dn\,C(G^+)\ge\frac dn\,C(G)-8u$ with probability tending to one, and the claim follows from Theorem~\ref{thm:main}.
\end{proof}

The exponential bound of Theorem~\ref{thm:main} holds for $G^+$ as well. Indeed, for given edges and costs of $G$ and given added edges, $N_\lambda$ is dominated by a binomial variable with parameters $m$ and $\min(1,\lambda/d)$, whose mean is $o(n)$. So $\PP(N_\lambda>\eps n)\le\e^{-c'n}$ for all large $n$, and the exceptional probabilities in Corollary~\ref{cor:close} are exponentially small too.

%% file: sections/07-other-laws.tex
\section{Other cost distributions}\label{sec:other}

We now prove Theorem~\ref{thm:matrix} and parts (1) to~(3) of Theorem~\ref{thm:phase}. Three things remain to be done: to treat general weights, to control the prices when $s<1$, and to remove the tail bound~\eqref{eq:tail}. Theorem~\ref{thm:main} does not depend on this section.

\subsection{General weights}\label{ss:poisson}
For regular graphs we have compared $G$ with $K_{d,d}$, a graph of the same degree. For a general matrix $x$ there is no such graph, and we also want to compare complete graphs of different sizes with each other. So we have to identify the limit of the numbers $\E\,C_\lambda/n$. The rule is the same as before. Only the argument for the marginals changes: instead of a tree in which every vertex has $d-1$ children, each joined to it by an open edge with probability $p$, we use its limit, a Poisson branching tree.

\begin{lemma}\label{lem:poisson}
Let $s,\lambda,\eta>0$, and let $m$ be the fractional matching of Proposition~\ref{prop:rule}. There are constants $\alpha\in[0,1]$ and $\beta\ge0$, depending only on $s$, $\lambda$ and $\eta$, such that along every diffuse sequence, and for every law satisfying~\eqref{eq:near},
\begin{equation}\label{eq:poisson}
   \sum_{e\in E}|\E m_e-\alpha x_e|=o(n)\qquad\text{and}\qquad\frac1n\,\E[Wm]\longrightarrow\beta .
\end{equation}
\end{lemma}

\begin{proof}
We first describe the limit. Let $\mathcal T$ be the random tree obtained from an edge, called the root edge, whose two ends start independent branching processes in which every vertex has a Poisson number of children with mean $\lambda^s$. One end of the root edge is called left and the other right, and the sides alternate along the tree. The edges of $\mathcal T$, including the root edge, carry independent costs with distribution function $(t/\lambda)^s$ on $[0,\lambda]$. All of them are open. Apply the rule to the part of $\mathcal T$ at distance at most $r$ from the root edge, and let $\sigma\in[0,1]$ be the expectation of the value on the root edge, and $\beta_0$ the expectation of this value times the cost of the root edge. These numbers depend only on the rule, $s$ and $\lambda$.

For $e\in E$ let $\sigma_e$ be the conditional expectation of $m_e$ given that $e$ is open, and let $\beta_e$ be the conditional expectation of $W_em_e$ given that $e$ is open. The conditioning makes sense since $F(t)>0$ for all $t>0$. We show that
\begin{equation}\label{eq:sigma}
   \sum_{e\in E}x_e|\sigma_e-\sigma|=o(n),\qquad\sum_{e\in E}x_e|\beta_e-\beta_0|=o(n).
\end{equation}

\emph{Labels.} Let $e=ij\in E$. Attach vertices of $L\cup R$ as labels to the vertices of $\mathcal T$, as follows. The ends of the root edge get the labels $i$ and $j$. If a vertex has label $v$, then each of its children independently gets the label $w$ with probability $x_{vw}$, where $x_{vw}$ is the weight of the edge joining $v$ and $w$, in either order. Equivalently, a vertex with label $v$ has, independently for each edge $vw\in E$, a Poisson number of children labelled $w$, with mean $\lambda^sx_{vw}$. The shape of the tree and its costs are independent of the labels. So for every $e$ the expected value of the rule on the root edge of the labelled tree is exactly $\sigma$.

\emph{Comparison.} Let $e$ be random, equal to a given edge with probability $x_e/n$, and condition the costs on $e$ being open. We compare the open graph around $e$, explored vertex by vertex up to distance $r$, with the labelled tree. Since $x$ is doubly stochastic, $i$ is uniform on $L$ and $j$ is uniform on $R$, and, conditionally on the shape of the tree, the label of each vertex of the tree is uniform on its side. Fix $K$ and $\rho\in(0,1)$. The two agree, vertex by vertex and with the correct labels, unless one of four things happens: the tree is large, or a large weight is met, or a label is repeated, or the number of open edges to some neighbour is not the corresponding Poisson number. We bound the probabilities one by one.
\begin{itemize}
\item The tree has more than $K$ vertices within distance $r$ of the root edge. This has a probability that depends only on $K$, and tends to zero as $K\to\infty$.
\item One of the first $K$ vertices has a label $v$ with $x_{vw}>\rho$ for some $w$. For a uniform label this has probability at most $\frac1n\#\{e:x_e>\rho\}\le a(x)/\rho^2$, so the total probability is at most $K\,a(x)/\rho^2$.
\item None of the above happens, but a child receives a label that has already appeared. For given $v$ and $w$ with $x_{vw}\le\rho$, a child labelled $w$ appears with probability at most $\lambda^s\rho$. The total probability is at most $\lambda^sK^2\rho$.
\item None of the above happens, but the children of some explored vertex $v$ do not correspond to the open edges $vw$ that have not been examined before. The latter are independent events of probability $F(\lambda x_{vw}^{1/s})$, and the former are independent Poisson variables with mean $\lambda^sx_{vw}$. They can be coupled so that they differ with probability at most
\[
   \sum_{w}\Bigl(\bigl|F(\lambda x_{vw}^{1/s})-\lambda^sx_{vw}\bigr|+\lambda^{2s}x_{vw}^2\Bigr)\le\sup_{0<y\le\rho}\Bigl|\frac{F(\lambda y^{1/s})}y-\lambda^s\Bigr|+\lambda^{2s}\rho ,
\]
because $\sum_wx_{vw}=1$. This tends to zero as $\rho\to0$. The edges examined before join $v$ to vertices already found; for these, the children in the tree have been taken into account in the previous item, and an unexamined edge from $v$ to a vertex already found is open with probability at most $O(\rho)$, which contributes at most $O(K^2\rho)$ in total.
\end{itemize}
The costs can be coupled as well. Given that $e'$ is open, its cost has distribution function $F(tx_{e'}^{1/s})/F(\lambda x_{e'}^{1/s})$ for $0\le t\le\lambda$, and this converges to $(t/\lambda)^s$ uniformly in $t$ as $x_{e'}\to0$. Using the same uniform variable for both, we get costs that are uniformly close when $\rho$ is small. This applies to the root edge too.

It remains to see that close costs lead to close values of the rule. For a given shape of the tree, that is, if the open edges are given, the rule consists of finitely many continuous operations, by \eqref{eq:mu}--\eqref{eq:mt}. So its value on the root edge is a continuous function of the costs in $[0,\lambda]$, and this function is uniformly continuous. There are finitely many shapes with at most $K$ vertices. Hence, for fixed $K$, the values on the two sides are close if the costs are close.

Altogether, for every $\xi>0$ the probability that $m_e$ and the value on the root edge of the labelled tree differ by more than $\xi$ tends to zero when $n\to\infty$, then $\rho\to0$, then $K\to\infty$. Both values lie in $[0,1]$, and for every fixed $e$ the expectation of the second one is $\sigma$. So $|\sigma_e-\sigma|$ is at most $\xi$ plus the probability, given $e$, that they differ by more than $\xi$. Averaging over $e$ proves the first part of~\eqref{eq:sigma}. The second part follows in the same way, as the costs are bounded by $\lambda$ and close to each other.

\emph{Conclusion.} We have $\E m_e=F(\lambda x_e^{1/s})\,\sigma_e$ and $\E[W_em_e]=F(\lambda x_e^{1/s})\,\beta_e$. By~\eqref{eq:open}, $\sum_e|F(\lambda x_e^{1/s})-\lambda^sx_e|=o(n)$. Together with~\eqref{eq:sigma} this gives~\eqref{eq:poisson} with $\alpha=\lambda^s\sigma$ and $\beta=\lambda^s\beta_0$. Finally $|m|\le n$ implies $\alpha\le1$.
\end{proof}

In particular~\eqref{eq:limitconst} holds for all diffuse sequences and all $\lambda,\eta>0$, so the results of Section~\ref{sec:comparison} apply to all diffuse sequences with controlled prices.

\begin{corollary}\label{cor:pen}
For each $\lambda>0$ there is a constant $b_s(\lambda)$, depending only on $s$ and $\lambda$, such that $C_\lambda/n\to b_s(\lambda)$ in every $L^p$, $p<\infty$, along every diffuse sequence and for every law satisfying~\eqref{eq:near}.
\end{corollary}

\begin{proof}
Let $\eta>0$. As $C_\lambda\le Wm+\lambda(n-|m|)$, Proposition~\ref{prop:rule}(1) and Lemma~\ref{lem:poisson} show that all limit points of $\E\,C_\lambda/n$, along all diffuse sequences, lie in the interval of length $\eta$ with right end $\beta+\lambda(1-\alpha)$. This interval depends only on $s$, $\lambda$ and $\eta$. Letting $\eta\to0$ we see that $\E\,C_\lambda/n$ converges and that the limit is the same for all sequences and laws. Convergence in $L^p$ follows from Lemma~\ref{lem:conc}, since $0\le C_\lambda/n\le\lambda$.
\end{proof}

By~\eqref{eq:Clambda} the constants $b_s(\lambda)$ are nondecreasing in $\lambda$. Put
\begin{equation}\label{eq:gammas}
   \gamma_s=\lim_{\lambda\to\infty}b_s(\lambda)\in(0,\infty].
\end{equation}
To see that $\gamma_s>0$, take $x_{ij}=1/n$ and let every vertex of $L$ pay the smaller of $\lambda$ and its cheapest edge. This gives $\E\,C_\lambda/n\ge\int_0^\lambda(1-F(tn^{-1/s}))^n\,\dif t$, and hence $b_s(\lambda)\ge\int_0^\lambda\e^{-t^s}\dif t>0$.

\begin{theorem}\label{thm:limit}
Along every diffuse sequence with controlled prices, $C_\infty/n\to\gamma_s$ in $L^p$ for all $p<\infty$, and $\gamma_s<\infty$. If the prices are exponentially controlled, then for every $\eps>0$ there is $c_\eps>0$ such that $\PP(|C_\infty/n-\gamma_s|>\eps)\le\e^{-c_\eps n}$ for all large $n$. Moreover $\gamma_1=\pi^2/6$.
\end{theorem}

\begin{proof}
Since $C_\lambda\le C_\infty$, we have $b_s(\lambda)\le\limsup\E\,C_\infty/n<\infty$ for all $\lambda$, so $\gamma_s<\infty$. Let $0<u<1$, and choose $\lambda$ so large that Corollary~\ref{cor:close} applies and $b_s(\lambda)\ge\gamma_s-u$. By Corollary~\ref{cor:pen}, $|\E\,C_\lambda/n-\gamma_s|\le2u$ for all large $n$. So $|C_\infty/n-\gamma_s|\le8u$ outside the exceptional event of Corollary~\ref{cor:close}. This proves convergence in probability, with exponentially small probabilities of deviation if the prices are exponentially controlled. All moments of $C_\infty/n$ are bounded, so convergence holds in every $L^p$.

For the last statement take $x_{ij}=1/n$ and exponential costs of mean one. Then $C_\infty/n=C(K_{n,n})$, and the prices are controlled by Proposition~\ref{prop:controlled}. By~\eqref{eq:parisi}, $\gamma_1=\lim H_2(n)=\pi^2/6$.
\end{proof}

\begin{remark}\label{rem:uniform}
The argument by contradiction in the proof of Theorem~\ref{thm:main} makes Theorem~\ref{thm:limit} uniform. For $s\ge1$ and a law satisfying~\eqref{eq:near} and~\eqref{eq:tail}, for every $\eps>0$ there are $a_0,c>0$ such that $\PP(|C_\infty/n-\gamma_s|>\eps)\le\e^{-cn}$ for every doubly stochastic matrix with $a(x)\le a_0$.
\end{remark}

\subsection{\texorpdfstring{Prices for $s<1$}{Prices for s<1}}\label{ss:small}
In this subsection $0<s<1$, the law of $Z$ satisfies~\eqref{eq:near} and~\eqref{eq:tail}, and there is a constant $T_0$ with $Z\le T_0$. We write $\delta=\delta(x)$, $m_*=m_*(x)$ and $U=\delta\,m_*^{-(1-s)/s}$ as in Theorem~\ref{thm:matrix}. The variables $Y_e$ are as in~\eqref{eq:Y}.

For $s<1$ a given average price difference can be produced by a few very large differences, and these are less unlikely than before. We therefore bound separately the weight of the edges with price difference of order $t$, for each dyadic value of $t$. The analogue of Lemma~\ref{lem:net} uses the truncated mass
\[
   \mass_T(g)=\sum_{e\in E}x_e\min\bigl(T,(g_e)_+\bigr).
\]

\begin{lemma}\label{lem:netsmall}
Let $0<s<1$ and $0<T<\infty$. Let $D\subset\R^E$ be a deterministic compact polytope of affine dimension at most $k$ and of diameter at most $2Bn$ in the norm $\norm\cdot$. Then for all $u>0$
\[
   \PP\bigl(\text{there is }g\in D\text{ with }g\le Y\text{ and }\mass_T(g)\ge un\bigr)
   \le\Bigl[2\Bigl(1+\frac{8B}u\Bigr)\Bigr]^k\exp\Bigl(-\frac{cn}4\,u\,T^{s-1}\Bigr).
\]
\end{lemma}

\begin{proof}
We follow the proof of Lemma~\ref{lem:net}, with the same net. For a point $b$ of the net use the concave function $\Phi_b(g)=\sum_{e:\,b_e>0}x_e\min(T,g_e)$. Again $\Phi_b\le\mass_T$. For $b_e>0$ the difference $\min(T,(g_e)_+)-\min(T,g_e)$ equals $(g_e)_-$, and therefore $\mass_T(g)-\Phi_b(g)\le\norm{g-b}$ as before. If the event occurs, then for some $b$ the maximizer $g^*$ of $\Phi_b$ on $D\cap\{g\le Y\}$ satisfies $\mass_T(g^*)\ge un/2$. Since $y^s\ge T^{s-1}\min(T,y)$ for $y\ge0$, we get $\sum_ex_e\pos{g_e^*}^s\ge T^{s-1}un/2$. Apply Lemma~\ref{lem:half} with $z=T^{s-1}un/2$ and add over the net.
\end{proof}

We also need a new choice of the centres. For a $d$-regular graph Lemma~\ref{lem:stars} gives about $nd^{-1/2}$ centres. This is too many here: the largest possible differences are of order $T=d^{1/s}$, and for these the exponent in Lemma~\ref{lem:netsmall} is only of order $n\,u\,d^{1-1/s}$, which is not much more than $n/d$ if $s$ is close to $1/2$. We therefore need a map with only $O(n\delta)$ values, that is, $O(n/d)$ for a $d$-regular graph.

If we mark the vertices with probability $4\delta$, a small but fixed proportion of the vertices has no marked neighbour. We could mark again for these vertices, and so on. But a mark made in a late round serves only the few vertices that are still waiting, and too many centres would be created. The remedy is to accept a marked vertex $y$ of round $t$ as a centre only if a good part of its neighbours, measured by weight, was still waiting in round $t$. There are few such vertices. If $y$ is not accepted, then most of its neighbours were served earlier, and we pass on to one of them (Figure~\ref{fig:walk}).

This random map is used in this subsection only. It need not fix its image.

\begin{lemma}\label{lem:renew}
There is an absolute constant $C$ and, for every $x$, a random map $\pi:L\cup R\to L\cup R$ independent of the costs, such that
\begin{equation}\label{eq:renew}
   \E|\im\pi|\le Cn\delta\qquad\text{and}\qquad\E\sum_v|f_v-f_{\pi(v)}|\le C\norm{\grad f}\ \text{ for every fixed }f.
\end{equation}
\end{lemma}

\begin{proof}
If $\delta\ge1/4$, let $\pi$ be the identity. Let $\delta<1/4$, and write $x_{vw}$ for the weight of the edge joining $v$ and $w$, in either order.

\emph{Construction.} Consider independent rounds $t=1,2,\dots$ In each round every vertex is marked with probability $4\delta$, independently. In addition, for every ordered pair $(v,w)$ of neighbours toss a coin that succeeds with probability $x_{vw}/\delta$, all coins and marks being independent. We say that $v$ \emph{sees} $w$ in this round if $w$ is marked and the coin of $(v,w)$ succeeds; this has probability $4x_{vw}$. Let $\tau_v$ be the first round in which $v$ sees some neighbour, and let $y_v$ be such a neighbour, selected by a fixed rule. In each round $v$ sees nobody with probability $\prod_w(1-4x_{vw})\le\e^{-4}$. Put $a=\e^{-4}$ and $S_t=\{v:\tau_v\ge t\}$. Then $\PP(v\in S_t)\le a^{t-1}$.

Now define a walk started at $v$. Let $t=\tau_v$ and go to $y_v$. If $\sum_{w\in S_t}x_{y_vw}\ge1/2$, stop there. Otherwise the neighbours of $y_v$ outside $S_t$ have total weight more than $1/2$; go to one of them, $w$, chosen with probability proportional to $x_{y_vw}$ and independently of the past, and continue from $w$ by the same rule. Since $\tau_w<t$, the walk stops. Let $\pi(v)$ be the vertex where it stops.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.5cm,y=.62cm,font=\small,>=Latex,
  dot/.style={circle,fill=black,inner sep=1.3pt},
  centre/.style={circle,draw=blue!60!black,fill=blue!15,inner sep=2.2pt},
  see/.style={->,blue!60!black,line width=.9pt},
  pass/.style={->,dashed,black!70,line width=.7pt}]
\foreach \y/\t in {3/{t_0},2/{t_1},1/{t_2}}
  \draw[black!20] (-.6,\y)--(6.1,\y) node[right,black] {round $\t$};
\node[dot,label=above:{$v_0$}] (v0) at (0,3) {};
\node[centre,label=above:{$y_0$}] (y0) at (1.3,3) {};
\node[dot,label=above:{$v_1$}] (v1) at (2.1,2) {};
\node[centre,label=above:{$y_1$}] (y1) at (3.4,2) {};
\node[dot,label=above:{$v_2$}] (v2) at (4.2,1) {};
\node[centre,label=above:{$y_2=\pi(v_0)$}] (y2) at (5.4,1) {};
\draw[see] (v0)--(y0);
\draw[see] (v1)--(y1);
\draw[see] (v2)--(y2);
\draw[pass] (y0)--(v1);
\draw[pass] (y1)--(v2);
\end{tikzpicture}
\caption{A walk that stops at $y_2$. The vertex $v_l$ first sees a marked neighbour, $y_l$, in round $t_l$ (solid arrows). At $y_0$ and $y_1$ most of the weight leads to vertices that saw a marked neighbour in an earlier round, and the walk goes on to one of them (dashed arrows).}\label{fig:walk}
\end{figure}

\emph{Number of centres.} If the walk stops at $y$ after a visit to a vertex $w$ with $\tau_w=t$, then $y$ is marked in round $t$ and has weight at least $1/2$ into $S_t$. At most $2|S_t|$ vertices $y$ have the latter property, and the marks of round $t$ are independent of $S_t$. Hence
\[
   \E|\im\pi|\le\sum_{t\ge1}4\delta\cdot2\,\E|S_t|\le\sum_{t\ge1}16\,\delta n\,a^{t-1}=\frac{16\,\delta n}{1-a}.
\]

\emph{Cost.} Let $v_0,y_0,v_1,y_1,\dots,v_j,y_j$ be a possible beginning of a walk, and let $t_0>t_1>\dots>t_j\ge1$. We claim that the probability that the walk from $v_0$ begins in this way, with $\tau_{v_l}=t_l$ for all $l$, is at most
\begin{equation}\label{eq:prefix}
   a^{t_0-1}\prod_{l=0}^j(4x_{v_ly_l})\prod_{l=0}^{j-1}(2x_{y_lv_{l+1}}).
\end{equation}
We may assume that the $v_l$ are different, since otherwise the event is empty. The event requires that $v_0$ sees nobody before round $t_0$, that $v_l$ sees $y_l$ in round $t_l$ for each $l$, and that the choices of the $v_{l+1}$ are made as prescribed. The rounds are independent. In round $t_0$, $v_0$ sees $y_0$ with probability $4x_{v_0y_0}$. In a round $t_l$ with $l\ge1$, the probability that $v_l$ sees $y_l$ while $v_0$ sees nobody is at most $a\cdot4x_{v_ly_l}$. Indeed, given that $v_0$ sees nobody, the conditional probability that $y_l$ is marked is at most $4\delta$, because the sightings of $v_0$ at its different neighbours are independent, and the coin of $(v_l,y_l)$ is independent of all this as $v_l\ne v_0$. In the other rounds before $t_0$, $v_0$ sees nobody with probability at most $a$. Finally, a choice of $v_{l+1}$ has conditional probability at most $2x_{y_lv_{l+1}}$. This proves~\eqref{eq:prefix}. If the walk goes on from $y_j$ to a given $v_{j+1}$, we may multiply the bound by $2x_{y_jv_{j+1}}$.

Sum over the times. We have $\sum a^{t_0-1}=\sum_{t_0}\binom{t_0-1}ja^{t_0-1}=a^j/(1-a)^{j+1}$. Next sum the products of the weights over all walks of a given length and all starting points, multiplied by $|f_v-f_w|$ for the last step $vw$. As the weights at each vertex add up to one, this gives $\sum_v\sum_wx_{vw}|f_v-f_w|=2\norm{\grad f}$. So the expected contribution of the steps $v_jy_j$ and $y_jv_{j+1}$ to $\sum_v|f_v-f_{\pi(v)}|$ is at most a constant times $(8a/(1-a))^j\norm{\grad f}$. Since $8a/(1-a)<1$, the sum over $j$ converges.
\end{proof}

The next lemma bounds the weight of the edges with price difference at least $t$. As in Lemma~\ref{lem:tail} we round the changes $f_v-f_{\pi(v)}$, now to multiples of $t/8$, and apply the bound for a subspace. Three quantities have to be compared: the logarithm of the number of rounding vectors, which is of order $n\frac Bt\log(\e+t/B)$; the dimension $O(n\delta)$, up to a logarithm; and the exponent in Lemma~\ref{lem:netsmall}, which is of order $n\,u\,t^{s-1}$ for the mass $un$. The number $u_t$ below is chosen so that the third quantity dominates the other two; its two summands correspond to the first and to the second quantity.

\begin{lemma}\label{lem:levels}
There are positive constants $A,c_1,C_1$, depending only on $c$ and $s$, with the following property. Let $B>0$, $t\ge B/8$ and $v_t=\delta t^{1-s}$, and suppose $v_t\le B$. Put
\begin{equation}\label{eq:ut}
   u_t=A\Bigl(Bt^{-s}\log\bigl(\e+t/B\bigr)+\sqrt{Bv_t}\Bigr).
\end{equation}
Then, except with probability at most $C_1\exp\bigl(-c_1n\delta\sqrt{B/v_t}\bigr)$, all $f$ with $\grad f\le W$ and $\norm{\grad f}\le2Bn$ satisfy
\begin{equation}\label{eq:cross}
   t\sum_{e:\,(\grad f)_e\ge t}x_e\le u_tn .
\end{equation}
\end{lemma}

\begin{proof}
Let $f$ be fixed with $\norm{\grad f}\le2Bn$. By Lemma~\ref{lem:renew} and Markov's inequality there is an absolute constant $C_2$ such that, with probability at least $1/2$, the random map satisfies
\begin{equation}\label{eq:goodsmall}
   |\im\pi|\le C_2n\delta\qquad\text{and}\qquad\sum_v|f_v-f_{\pi(v)}|\le C_2Bn .
\end{equation}
As in Lemma~\ref{lem:tail}, it is enough to fix a map $\pi$ with $|\im\pi|\le C_2n\delta$, to bound the probability that~\eqref{eq:cross} fails for some $f$ that satisfies the second condition in~\eqref{eq:goodsmall}, and to multiply the bound by two at the end.

Let $h=t/8$ and round $f_v-f_{\pi(v)}$ towards zero to a multiple $h\nu_v$ of $h$. Then $\sum_v|\nu_v|\le8C_2Bn/t$. As $t/B\ge1/8$, the count in the proof of Lemma~\ref{lem:tail} shows that the number of possible vectors $\nu$ is at most
\[
   \exp\bigl(C_3n(B/t)\log(\e+t/B)\bigr)
\]
with an absolute constant $C_3$. For fixed $\nu$ put $g'=\grad(f\circ\pi+h\nu)-2h\ind$. Then $\grad f-\frac t2\ind\le g'\le\grad f$. Since the rounding is towards zero, the numbers $f_v-f_{\pi(v)}-h\nu_v$ are bounded by $|f_v-f_{\pi(v)}|$, and since the weights at each vertex add up to one,
\[
   \norm{g'+2h\ind}\le\norm{\grad f}+\sum_v|f_v-f_{\pi(v)}|\le(2+C_2)Bn .
\]
So $g'$ lies in the intersection of an affine subspace of dimension at most $C_2n\delta$, depending only on $\pi$ and $\nu$, with a ball of radius $(2+C_2)Bn$ centred at $-2h\ind$. The diameter of this polytope is at most a constant times $Bn$, even if $t$ is much larger than $B$.

If~\eqref{eq:cross} fails for $f$, then $g'_e\ge t/2$ on the edges with $(\grad f)_e\ge t$, and so $\mass_t(g')>u_tn/2$. If also $\grad f\le W$, then $g'\le Y$. By Lemma~\ref{lem:netsmall} with $T=t$ and $u=u_t/2$, after summation over $\nu$, the probability of this is at most the exponential of
\[
   C_3n\frac Bt\log\Bigl(\e+\frac tB\Bigr)+C_4n\delta\log\Bigl(2+\frac{C_4B}{u_t}\Bigr)-\frac c8\,n\,u_t\,t^{s-1},
\]
where $C_4$ is absolute. The first summand in~\eqref{eq:ut} contributes $-\frac{cA}8n\frac Bt\log(\e+t/B)$ to the last term, which absorbs the first term if $A$ is large. For the second summand, note that $t^{s-1}=\delta/v_t$, so that it contributes $-\frac{cA}8n\delta\sqrt{B/v_t}$. If $A\ge1$, then $B/u_t\le\sqrt{B/v_t}$, and as $B/v_t\ge1$ we have $\log(2+C_4\sqrt{B/v_t})\le C_5\sqrt{B/v_t}$. So for large $A$ the second term is absorbed as well, and what is left is at most $-c_1n\delta\sqrt{B/v_t}$.
\end{proof}

We now add these bounds over dyadic values of $t$. Up to a constant factor, the mass of $\grad f$ is at most $n\sum_tu_t$ plus the contribution of the small differences. Both parts of $u_t$ give geometric sums. The first is dominated by the smallest $t$, of order $B$; it is of order $B^{1-s}$, which is small compared with $B$. The second is dominated by the largest possible $t$, and this is where the quantity $U$ comes from.

\begin{proposition}\label{prop:small}
Let $S=1$ if $x_{ij}=1/n$ for all $i,j$, and $S=1+U$ otherwise. There are constants $C_6,c_3>0$, depending only on $c$, $s$ and $T_0$, such that for all $B\ge C_6S$
\begin{equation}\label{eq:masssmall}
   \PP\bigl(\text{there is }f\text{ with }\grad f\le W,\ J(f)\ge0,\ \mass(\grad f)\ge Bn\bigr)\le C_6\exp\bigl(-c_3(B/S)^{s/2}\bigr).
\end{equation}
In particular, all moments of $C_\infty/(Sn)$ are bounded by constants depending only on $c$, $s$, $T_0$ and the order of the moment. Every sequence with $U\to0$ is diffuse and has controlled prices, and so does the sequence $x_{ij}=1/n$, $n\to\infty$.
\end{proposition}

\begin{proof}
Suppose that there is a vector $f$ as in~\eqref{eq:masssmall}. Scaling it down as in Lemma~\ref{lem:exp} we may assume $\mass(\grad f)=Bn$, hence $\norm{\grad f}\le2Bn$.

\emph{A bound for all differences.} Every difference $(\grad f)_e$ is at most
\[
   T=T_0m_*^{-1/s},
\]
since $W_e\le T$. For the constant matrix $x_{ij}=1/n$ we use instead $T=6Bn$. This is justified as follows. For $i\in L$ and $j\in R$ average the identity $f_i-f_j=(f_i-f_{j'})+(f_{j'}-f_{i'})+(f_{i'}-f_j)$ over all $i'\in L$, $j'\in R$. The averages of the first and of the last term are at most $\norm{\grad f}$ in absolute value, and that of the middle term is at most $\norm{\grad f}/n$. The sum is at most $3\norm{\grad f}\le6Bn$.

\emph{Summation over levels.} Put $v_*=\delta T^{1-s}$. In general $v_*=T_0^{1-s}U$. For the constant matrix with $T=6Bn$ we have $v_*=(6B)^{1-s}n^{-s}$. In both cases $v_*\le B$ if $B\ge C_6S$ and $C_6$ is large. Let $t$ run through the values $2^lB/8\le T$, $l\ge0$. If there is no such value, then $\mass(\grad f)\le Bn/8$, which is impossible. Otherwise~\eqref{eq:ut} gives
\begin{equation}\label{eq:sumut}
   \sum_tu_t\le C_sA\bigl(B^{1-s}+\sqrt{Bv_*}\bigr),
\end{equation}
because the first summands are at most a constant times $B^{1-s}(l+1)2^{-ls}$, and the second summands form a geometric progression that increases with $t$, with largest term at most $\sqrt{Bv_*}$. If~\eqref{eq:cross} holds for all these $t$, then, distinguishing the edges with $(\grad f)_e<B/8$ and those with $t\le(\grad f)_e<2t$,
\[
   \mass(\grad f)\le n\Bigl(\frac B8+2\sum_tu_t\Bigr).
\]
By~\eqref{eq:sumut} the right side is less than $Bn$ if $B\ge C_6S$ and $C_6$ is large. This is a contradiction. So~\eqref{eq:cross} fails for some $t$. By Lemma~\ref{lem:levels} the probability of this is at most
\begin{equation}\label{eq:failsum}
   \sum_tC_1\exp\bigl(-c_1n\delta\sqrt{B/v_t}\bigr)\le C_7\exp\bigl(-c_4n\delta\sqrt{B/v_*}\bigr),
\end{equation}
because the exponents grow geometrically when $t$ decreases, with ratio $2^{(1-s)/2}$, and $n\delta\ge1$ and $B/v_*\ge1$.

In general $v_*\le T_0^{1-s}S$, so $n\delta\sqrt{B/v_*}$ is at least a constant times $(B/S)^{1/2}\ge(B/S)^{s/2}$. For the constant matrix $\sqrt{B/v_*}=\sqrt{6^{s-1}B^sn^s}$ is at least a constant times $B^{s/2}$. This proves~\eqref{eq:masssmall}. As $C_\infty\le\mass(\grad f)$ for an optimal $f$, the moments of $C_\infty/(Sn)$ are bounded.

\emph{Controlled prices.} We have $m_*\le1$, so $a(x)\le\delta\le U$, and a sequence with $U\to0$ is diffuse. For such a sequence, and for the constant matrices, $S$ is bounded, and $v_*\to0$ for every fixed $B$. Take $B_0$ large and fixed. By~\eqref{eq:failsum}, with $n\delta\ge1$, the probability in~\eqref{eq:masssmall} tends to zero for $B=B_0$. So~\eqref{eq:C1} holds with the constant $2B_0$. To prove~\eqref{eq:C2}, let $B=2B_0$, let $H\ge B$, and use the levels $t=2^lH\le T$, with the same $T$ as before. If~\eqref{eq:cross} holds for all these $t$, then
\[
   \sum_ex_e\pos{(\grad f)_e-H}\le2n\sum_tu_t\le C_sA\,n\Bigl(BH^{-s}\log\bigl(\e+H/B\bigr)+\sqrt{Bv_*}\Bigr)
\]
with a new constant $C_s$. The first term is at most $un/2$ if $H$ is large, and the second tends to zero after division by $n$. The exceptional probability is again bounded as in~\eqref{eq:failsum} and tends to zero.
\end{proof}

\subsection{General distributions and proofs of the theorems}
Until now we have assumed~\eqref{eq:tail}, and bounded support if $s<1$. We remove these assumptions by truncating the variables $Z_e$.

Fix $t>0$. Let $C^{(t)}$ be the least cost of a perfect matching when every $Z_e$ is replaced by $\min(Z_e,t)$. The truncated law still satisfies~\eqref{eq:near}, with the same $s$, and it satisfies~\eqref{eq:tail} for some $c>0$. To see the latter, choose $y_0\in(0,t)$ with $F(y)\ge y^s/2$ for $y\le y_0$; then $1-F(y)\le\e^{-y^s/2}$ for $y\le y_0$, and for $y_0<y<t$ we have $1-F(y)\le1-F(y_0)<1$, which is at most $\e^{-ct^s}\le\e^{-cy^s}$ if $c$ is small. The same applies to the truncation at $t/2$.

\begin{lemma}\label{lem:truncation}
Let $1\le p<\infty$ and $\E Z^p<\infty$. Put $K_t=\bigl(\E[(Z-t)_+^p\mid Z\ge t]\bigr)^{1/p}$ if $\PP(Z\ge t)>0$, and $K_t=0$ otherwise. Then
\begin{equation}\label{eq:truncation}
   0\le C_\infty-C^{(t)}\qquad\text{and}\qquad\Lp{C_\infty-C^{(t)}}\le\frac{2K_t}t\,\Lp{C^{(t)}-C^{(t/2)}} .
\end{equation}
\end{lemma}

\begin{proof}
The first inequality is clear. Let $M_t$ be an optimal perfect matching for the costs truncated at $t$, chosen as a function of the truncated costs. Use it for the costs truncated at $t/2$. Each edge of $M_t$ with $Z_e\ge t$ then costs $\frac t2x_e^{-1/s}$ less than before, and the other edges do not cost more. Hence
\[
   \sum_{e\in M_t,\,Z_e\ge t}x_e^{-1/s}\le\frac2t\bigl(C^{(t)}-C^{(t/2)}\bigr).
\]
On the other hand, for the original costs $M_t$ costs $\sum_{e\in M_t,\,Z_e\ge t}x_e^{-1/s}(Z_e-t)$ more than $C^{(t)}$. Conditionally on the truncated costs, the variables $Z_e$ with $\min(Z_e,t)=t$ are independent and have the law of $Z$ given $Z\ge t$. By the triangle inequality for the conditional $L^p$ norm,
\[
   \bigl(\E\bigl[(C_\infty-C^{(t)})^p\mid\text{truncated costs}\bigr]\bigr)^{1/p}\le K_t\sum_{e\in M_t,\,Z_e\ge t}x_e^{-1/s}\le\frac{2K_t}t\bigl(C^{(t)}-C^{(t/2)}\bigr).
\]
Take the $L^p$ norm of both sides.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:matrix} and of Theorem~\ref{thm:phase}(1)--(3)]
Let the law of $Z$ satisfy~\eqref{eq:near} and $\E Z^p<\infty$. Fix $t>0$, say $t=1$.

\emph{Convergence.} Consider a sequence of one of the following three kinds: $s\ge1$ and $a(x)\to0$; or $s<1$ and $U\to0$; or $x_{ij}=1/n$ and $s$ arbitrary. The sequence is diffuse. For the laws truncated at $t$ and at $t/2$ it has controlled prices, by Proposition~\ref{prop:controlled} if $s\ge1$ and by Proposition~\ref{prop:small} if $s<1$. By Theorem~\ref{thm:limit}, $C^{(t)}/n$ and $C^{(t/2)}/n$ both tend to $\gamma_s$ in $L^p$. This also shows that $\gamma_s$ is finite for every $s>0$. By~\eqref{eq:truncation}, $C_\infty/n\to\gamma_s$ in $L^p$. We have thus proved the convergence statements in Theorem~\ref{thm:matrix}. The exponential bound in Theorem~\ref{thm:matrix}(1) is part of Theorem~\ref{thm:limit}, by Proposition~\ref{prop:controlled}.

With $x_e=1/d$ on the edges of a $d$-regular graph we have $C_\infty/n=Y_G$, $a(x)=1/d$ and, for $s<1$, $U=\frac1d\,d^{(1-s)/s}=d^{1/s-2}$. This tends to zero as $d\to\infty$ if $s>1/2$. So Theorem~\ref{thm:phase}(2) follows, and the case $x_{ij}=1/n$ is Theorem~\ref{thm:phase}(1). The value of $\gamma_1$ is given in Theorem~\ref{thm:limit}.

\emph{Upper bounds.} By~\eqref{eq:truncation} and $0\le C^{(t/2)}\le C^{(t)}$ we have
\[
   \Lp{C_\infty}\le\Bigl(1+\frac{2K_t}t\Bigr)\Lp{C^{(t)}} .
\]
If $s<1$, then $\Lp{C^{(t)}/n}\le K(1+U)$ by Proposition~\ref{prop:small}, for every doubly stochastic matrix. This proves the bound in Theorem~\ref{thm:matrix}(2) and, with $U=d^{1/s-2}$, the one in Theorem~\ref{thm:phase}(3). If $s\ge1$, then $\Lp{C^{(t)}/n}$ is bounded by Lemma~\ref{lem:exp}, which applies to every doubly stochastic matrix, without any condition on $a(x)$. This proves Theorem~\ref{thm:phase}(3) for $s\ge1$, for all $d\ge1$.
\end{proof}

\begin{remark}
Corollary~\ref{cor:added} extends to all laws with $s>1/2$ and $\E Z^p<\infty$, with the scale $d^{1/s}/n$ and the limit $\gamma_s$. In the proof an added edge now has multiplied cost at most $\lambda$ with probability $F(\lambda d^{-1/s})=O(1/d)$, so that again $\E N_\lambda=o(n)$. By Corollary~\ref{cor:pen}, $C_\lambda/n\to b_s(\lambda)$ in probability for every law satisfying~\eqref{eq:near}, and $b_s(\lambda)$ is close to $\gamma_s$ if $\lambda$ is large.
\end{remark}

%% file: sections/08-threshold.tex
\section{Graphs with compulsory expensive edges}\label{sec:threshold}

It remains to prove part~(4) of Theorem~\ref{thm:phase}. We need regular graphs in which every perfect matching must use many edges from a small set. We adapt a construction with parallel chains of bipartite blocks that was used by Goel, Kapralov and Khanna~\cite{GKK10} and by Glebov, Luria and Simkin~\cite{GLS21} to show that random subgraphs of regular bipartite graphs may fail to have a perfect matching. Here we need its effect on the cost.

\subsection{The construction}
Let $d\ge2$, and let either $D=d$ or $D\ge2d$. Let $\kappa$ be a constant, to be chosen later, and $\ell=\lceil\kappa\log D\rceil$. The graph has one special vertex $v_L\in L$, one special vertex $v_R\in R$, and $D$ disjoint chains, each consisting of $\ell$ blocks. A block has $d$ vertices in $L$ and $d$ vertices in $R$, and one vertex on each side is called its \emph{exit} (in $L$) and its \emph{entry} (in $R$). Inside a block all weights are $1/d$, except that the edge from the exit to the entry has weight $\frac1d-\frac1D$. The following \emph{links} have weight $1/D$, for every chain:
\begin{itemize}
\item from $v_L$ to the entry of the first block;
\item from the exit of each block except the last to the entry of the next block;
\item from the exit of the last block to $v_R$.
\end{itemize}
All other weights are zero (Figure~\ref{fig:chains}). The matrix $x$ is doubly stochastic and its support is connected. We have
\begin{equation}\label{eq:chainparam}
   n=1+D\ell d,\qquad\delta(x)=\frac1d,\qquad m_*(x)=\frac1D .
\end{equation}
If $D=d$, the edge between exit and entry disappears, and the support is a simple $d$-regular graph whose edges all have weight $1/d$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.75cm,y=1cm,font=\small,>=Latex,
  block/.style={draw,rounded corners=2pt,minimum width=1.15cm,minimum height=.56cm,fill=black!4},
  wire/.style={->,blue!60!black,line width=.9pt},
  special/.style={circle,draw,inner sep=2pt}]
\node[special] (u) at (0,0) {$v_L$};
\node[special] (v) at (5,0) {$v_R$};
\foreach \n/\y in {1/1.15,2/.2,3/-1.15}{
  \node[block] (a\n) at (1,\y) {};
  \node[block] (b\n) at (2,\y) {};
  \node (c\n) at (3,\y) {$\cdots$};
  \node[block] (e\n) at (4,\y) {};
  \draw[wire] (u)--(a\n.west);
  \draw[wire] (a\n)--(b\n);
  \draw[wire] (b\n)--(c\n);
  \draw[wire] (c\n)--(e\n);
  \draw[wire] (e\n.east)--(v);}
\foreach \x in {1,2,4} \node at (\x,-.42) {$\vdots$};
\node at (1,1.65) {\footnotesize block $1$};
\node at (2,1.65) {\footnotesize block $2$};
\node at (4,1.65) {\footnotesize block $\ell$};
\end{tikzpicture}
\caption{The $D$ parallel chains. Each rectangle has $d$ vertices on each side; links arrive at its entry (in $R$) and leave from its exit (in $L$). A block that uses its incoming link must use its outgoing link, so a perfect matching uses all the links of exactly one chain.}\label{fig:chains}
\end{figure}

\subsection{The lower bound}
Consider a perfect matching. As in Proposition~\ref{prop:ring}(1), counting the matched vertices of a block on both sides shows that the link at its entry is used if and only if the link at its exit is used. Since $v_L$ is matched, by a link to some chain, all the $\ell+1$ links of this chain are used.

These links are few, but each of them costs $D^{1/s}Z_e$, and $\ell$ is just large enough for no chain to be cheap. Let $F$ be a law satisfying~\eqref{eq:near}. Then $\E\e^{-Z}<1$. Choose $a>0$ with $q=\e^a\,\E\e^{-Z}<1$, and $\kappa$ with $\kappa\log(1/q)>1$. For each chain, by Markov's inequality,
\[
   \PP\Bigl(\sum_{e\text{ link of the chain}}Z_e<a(\ell+1)\Bigr)\le\e^{a(\ell+1)}\bigl(\E\e^{-Z}\bigr)^{\ell+1}=q^{\ell+1},
\]
and $Dq^{\ell+1}\to0$ as $D\to\infty$. So with probability tending to one the links of every chain cost at least $aD^{1/s}(\ell+1)$ in total.

When this holds, remove from an optimal perfect matching the $\ell+1$ links that it contains, and pay a penalty $\lambda$ for each of them. This gives
\begin{equation}\label{eq:gap}
   \frac{C_\infty}n\ge\frac{C_\lambda}n+\frac{(aD^{1/s}-\lambda)(\ell+1)}{1+D\ell d}
\end{equation}
for every fixed $\lambda>0$. As $D\to\infty$ the last term equals
\begin{equation}\label{eq:gapsize}
   (a+o(1))\,\frac{D^{1/s-1}}d .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:phase}(4)]
Let $D=d\to\infty$. The graphs are connected, simple and $d$-regular, $C_\infty/n=Y_G$, and~\eqref{eq:gapsize} equals $(a+o(1))\,d^{1/s-2}$.

If $s<1/2$, then~\eqref{eq:gap} with $\lambda=1$ and $C_\lambda\ge0$ gives $Y_G\ge\frac a2d^{1/s-2}$ with probability tending to one.

Let $s=1/2$. Then~\eqref{eq:gapsize} tends to $a$. Choose $\lambda$ with $b_s(\lambda)>\gamma_s-a/4$; this is possible since $\gamma_s=\lim b_s(\lambda)$ is finite. The sequence is diffuse, so $C_\lambda/n\to b_s(\lambda)$ in probability by Corollary~\ref{cor:pen}. It follows from~\eqref{eq:gap} that $Y_G\ge\gamma_s+a/2$ with probability tending to one.
\end{proof}

For $s=1$ the additional term~\eqref{eq:gapsize} is of order $1/d$ when $D=d$, in agreement with Theorem~\ref{thm:main}: the compulsory links are still there, but there are too few of them to matter. For $s>1/2$ the term also tends to zero.

\begin{remark}
For the matrices of this section with $0<s<1$, the expression $D^{1/s-1}/d$ in~\eqref{eq:gapsize} is exactly the quantity $U$ of Theorem~\ref{thm:matrix}. So the bound $K(1+U)$ in that theorem has the right order. Moreover, for any $0<s<1$ we can choose $D\ge2d$ so large compared with $d$ that $U\to\infty$, although $\delta(x)=1/d\to0$. Hence, in contrast with the case $s\ge1$, for $s<1$ the condition that $a(x)$, or even $\delta(x)$, tends to zero is not sufficient for the convergence of $C_\infty/n$ to $\gamma_s$.
\end{remark}

%% file: sections/09-formal.tex
\section{Formal verification}\label{sec:formal}

Theorem~\ref{thm:main}, for exponential costs, has been proved in Lean~4 (version \leanversion) with the library Mathlib (same version). The formal theorem has no hypothesis: apart from Mathlib, everything it uses is proved in the development, including the formula~\eqref{eq:parisi} for complete graphs. The development is \leanrepository.

\subsection*{What the formal statements say}
The file to read is \leanfilestatement. It imports only Mathlib. A simple bipartite graph on $n+n$ vertices is a set $E$ of pairs (left vertex, right vertex), the costs are independent with the exponential law of rate one, and $C(E)$ is the least cost of a perfect matching. There are four statements.
{\sloppy
\begin{itemize}
\item \leanmain: for every $p\in[1,\infty)$ and $\eps>0$ there are $d_0$ and $c>0$ such that for all $n\ge d\ge d_0$ and every $d$-regular graph $E$ on $n+n$ vertices
\[
   \Bigl\lVert\frac dn\,C(E)-\frac{\pi^2}6\Bigr\rVert_p\le\eps\qquad\text{and}\qquad\PP\Bigl(\Bigl|\frac dn\,C(E)-\frac{\pi^2}6\Bigr|>\eps\Bigr)\le\e^{-cn}.
\]
This is Theorem~\ref{thm:main} for exponential costs.
\item \leanconjecture: $\frac dn\,\E\,C\to\frac{\pi^2}6$ along every sequence of $d$-regular graphs with $d\to\infty$. This is Conjecture~1 of~\cite{FJ17}.
\item \leancomplete: the formula~\eqref{eq:parisi} for all $n$.
\item \leanring: the ring of Section~\ref{sec:example} is $d$-regular, and $\frac dn\,\E\,C\to\frac{\pi^2}6$ as $d\to\infty$, uniformly in the number of blocks.
\end{itemize}
\par}
In \leanfilestatement{} the proofs are left open; they are given under the same names in \leanfilesolution. They depend only on the three standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The script \leanfilecheck{} builds the project and checks this. So a reader who trusts Lean and Mathlib only has to compare the statements in this one file with the text.

\subsection*{Relation with the text}
The formal proof is that of Sections~\ref{sec:prices} to~\ref{sec:comparison} and Appendix~\ref{app:complete}, in the special case $s=1$, $x_e=1/d$. In particular, the rule of Section~\ref{sec:local} and the comparison with $K_{d,d}$ were found in the course of the formalization. The passage to a Poisson branching tree in Section~\ref{ss:poisson} is not part of the formal proof; it is used for Theorems~\ref{thm:phase} and~\ref{thm:matrix} only. Some steps are done differently in Lean, because this was more convenient:
\begin{itemize}
\item in Lemma~\ref{lem:half}, a strictly concave function takes the place of the lexicographic rule for ties;
\item in Lemmas~\ref{lem:tail} and~\ref{lem:tests}, the number of centres is $\theta n$ for a small constant $\theta$, instead of $o(n)$;
\item in Lemma~\ref{lem:tests}, the patterns are counted with the Sauer--Shelah lemma instead of faces of arrangements;
\item the duality~\eqref{eq:dual} is proved with potentials given by shortest paths;
\item uniformity over all graphs is obtained directly, by choosing all constants before the graph, instead of the argument by contradiction.
\end{itemize}

\subsection*{What has not been formalized}
The following results rest on the written proofs alone: Theorem~\ref{thm:main} for uniform costs; Theorems~\ref{thm:phase} and~\ref{thm:matrix}, that is, all of Sections~\ref{sec:other} and~\ref{sec:threshold} and the statements of Sections~\ref{sec:prices} to~\ref{sec:comparison} for general weights or for $s\ne1$; the explicit bounds and the description of the perfect matchings in Proposition~\ref{prop:ring}; and Corollary~\ref{cor:added}.

%% file: sections/appendix-complete.tex
\section{The random assignment problem on complete graphs}\label{app:complete}

We prove~\eqref{eq:parisi}, that is,
\[
   \E\,C(K_{n,n})=\sum_{j=1}^n\frac1{j^2}
\]
for independent exponential costs of mean one. The formula was conjectured by Parisi~\cite{Par98} and first proved in \cite{LW04,NPS05}; Aldous~\cite{Ald01} had proved the limit $\pi^2/6$ by a different method. We follow the short proof of W\"astlund~\cite{Was09}, whose idea is to add one row with very expensive entries and to ask how likely it is to be used. With this appendix, the proof of Theorem~\ref{thm:main} is complete in this paper.

\subsection*{Nested optimal matchings}
Let $A$ be a finite set of rows and $B$ a set of $n$ columns, with costs $w_{ab}\ge0$. For $S\subset A$ and $B'\subset B$ with $|S|\le|B'|$ let $c(S,B')$ be the least cost of a matching that covers all rows of $S$ and uses columns of $B'$. For $k\le\min(|A|,|B'|)$ let $C_k(A,B')$ be the minimum of $c(S,B')$ over all sets $S$ of $k$ rows of $A$.

\begin{lemma}\label{lem:nested}
Let $k<\min(|A|,n)$ and let $S$ be a set of $k$ rows with $c(S,B)=C_k(A,B)$. Then there is a row $a\notin S$ with $c(S\cup\{a\},B)=C_{k+1}(A,B)$.
\end{lemma}

\begin{proof}
Let $M$ be a matching of cost $c(S,B)$ that covers $S$, and let $N$ be a matching with $k+1$ edges of cost $C_{k+1}(A,B)$. The components of the symmetric difference of $M$ and $N$ are alternating paths and cycles. As $N$ has one edge more than $M$, one of these components, $P$, contains one more edge of $N$ than of $M$. Exchange the edges of $M$ and $N$ on $P$. We get matchings $M'$ with $k+1$ edges and $N'$ with $k$ edges, and the total cost of $M'$ and $N'$ is that of $M$ and $N$. Since $N'$ costs at least $C_k(A,B)$, which is the cost of $M$, the cost of $M'$ is at most that of $N$, so it is $C_{k+1}(A,B)$. The path $P$ joins a row and a column that are not covered by $M$, so $M'$ covers $S$ and one more row.
\end{proof}

So optimal sets of rows can be found greedily. Let $S_0=\emptyset$, and let $S_{k+1}$ be obtained from $S_k$ by adding a row $a\notin S_k$ for which $c(S_k\cup\{a\},B)$ is smallest. By Lemma~\ref{lem:nested} and induction, $c(S_k,B)=C_k(A,B)$ for all $k\le\min(|A|,n)$.

\subsection*{The probability that a row is chosen}
Let the rows be independent, and let the entries of row $a$ be independent exponential variables of rate $\rho_a>0$.

\begin{lemma}\label{lem:race}
Let $k<\min(|A|,n)$. Conditionally on the rows chosen in the first $k$ steps and on their order, the next row is $a$ with probability $\rho_a/\sum_{a'}\rho_{a'}$, for each row $a$ not chosen so far, where $a'$ runs over the rows not chosen so far. Almost surely there are no ties.
\end{lemma}

\begin{proof}
For a set $S$ of fewer than $n$ rows and a row $a\notin S$ consider the column used by $a$. This gives
\[
   c(S\cup\{a\},B)=c(S,B)+\min_{b\in B}\bigl(w_{ab}+\delta_S(b)\bigr),\qquad\delta_S(b)=c(S,B\setminus\{b\})-c(S,B)\ge0,
\]
where $\delta_S$ depends only on the rows in $S$. Suppose that the rows $a_1,\dots,a_k$ have been chosen in this order, put $S=\{a_1,\dots,a_k\}$, and fix the entries of these rows. For a row $a\notin S$ the information that it was not chosen in the first $k$ steps means that for all $j<k$ the minimum of $w_{ab}+\delta_{S_j}(b)$ over $b$ is larger than the value $v_j$ attained by $a_{j+1}$. This is the condition $w_{ab}>\theta_b$ for all $b$, where
\[
   \theta_b=\max\Bigl(0,\max_{j<k}\bigl(v_j-\delta_{S_j}(b)\bigr)\Bigr)
\]
is the same for all rows $a\notin S$. Since exponential variables have no memory, the differences $w_{ab}-\theta_b$ are, under this condition, independent exponential variables of rate $\rho_a$. Hence $D_a=\min_b(w_{ab}+\delta_S(b))$ satisfies
\[
   \PP(D_a>t)=\exp\bigl(-\rho_aG(t)\bigr),\qquad G(t)=\sum_{b\in B}\pos{t-\theta_b-\delta_S(b)},
\]
independently for the different rows $a\notin S$, with the same function $G$, which is continuous and nondecreasing. So the variables $G(D_a)$ are independent and exponential with rates $\rho_a$. Almost surely they are different, and their order is that of the $D_a$. The smallest one belongs to $a$ with probability $\rho_a/\sum_{a'}\rho_{a'}$.
\end{proof}

\subsection*{An additional row}
Let $V(m,n,k)$ be the expected value of $C_k(A,B)$ for $m$ rows, $n$ columns and exponential costs of mean one.

\begin{lemma}\label{lem:recursion}
For $1\le k\le\min(m,n)$,
\[
   n\bigl(V(m,n,k)-V(m,n-1,k-1)\bigr)=\sum_{i=0}^{k-1}\frac1{m-i}.
\]
\end{lemma}

\begin{proof}
Let $A'$ be a set of $m$ rows with entries of rate one, and add a row $0$ with entries $w_{0b}$ of rate $h>0$. Let $A=A'\cup\{0\}$. By Lemma~\ref{lem:race} the row $0$ is not among the first $k$ chosen rows with probability
\begin{equation}\label{eq:notchosen}
   \prod_{i=0}^{k-1}\frac{m-i}{m-i+h}.
\end{equation}
We compute this probability in a second way. For $b\in B$ put
\[
   X_b=C_k(A',B)-C_{k-1}(A',B\setminus\{b\}).
\]
This is nonnegative: from a matching with $k$ edges remove the edge in column $b$, or any edge if there is none. Since
\[
   C_k(A,B)=\min\Bigl\{C_k(A',B),\ \min_{b\in B}\bigl(w_{0b}+C_{k-1}(A',B\setminus\{b\})\bigr)\Bigr\},
\]
the row $0$ is chosen if $w_{0b}<X_b$ for some $b$, and it is not chosen if $w_{0b}>X_b$ for all $b$. The variables $X_b$ depend only on the rows of $A'$, so they are independent of the row $0$, and equality has probability zero. Hence the probability that row $0$ is not chosen is $\E\exp(-h\sum_bX_b)$. This equals~\eqref{eq:notchosen} for every $h>0$. Taking the derivative at $h=0$, we get
\[
   \E\sum_{b\in B}X_b=\sum_{i=0}^{k-1}\frac1{m-i};
\]
the derivative and the expectation may be exchanged by dominated convergence, since $0\le(1-\e^{-hX})/h\le X$ for $X=\sum_bX_b$, which is integrable. Finally $\E X_b=V(m,n,k)-V(m,n-1,k-1)$ for each of the $n$ columns.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:parisi}]
Apply Lemma~\ref{lem:recursion} with $m=n$ rows, $q$ columns and $k=q$, for $q=1,\dots,n$, and add the results. Since $V(n,0,0)=0$ and $\E\,C(K_{n,n})=V(n,n,n)$, this gives, with $l=n-i$,
\[
   \E\,C(K_{n,n})=\sum_{q=1}^n\frac1q\sum_{i=0}^{q-1}\frac1{n-i}=\sum_{\substack{1\le q,l\le n\\q+l\ge n+1}}\frac1{ql}.
\]
Call this number $\Phi(n)$. When $n$ is replaced by $n+1$, the pairs $(q,l)$ with $q=n+1$ or $l=n+1$ are added to the sum, and the pairs with $q+l=n+1$ are removed. The first contribute $\frac2{n+1}\sum_{q\le n}\frac1q+\frac1{(n+1)^2}$. The second contribute
\[
   \sum_{q=1}^n\frac1{q(n+1-q)}=\frac1{n+1}\sum_{q=1}^n\Bigl(\frac1q+\frac1{n+1-q}\Bigr)=\frac2{n+1}\sum_{q=1}^n\frac1q .
\]
Hence $\Phi(n+1)-\Phi(n)=1/(n+1)^2$. As $\Phi(1)=1$, the formula follows.
\end{proof}

%% file: sections/declaration.tex
\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The original manuscripts were produced with \originaltools: it contributed to the search for the proofs, including their main ideas, and to the first version of the text. Claude (Anthropic; the models Opus~5.6 and Sonnet~5.6, used through Claude Code) was then used to prepare this version: rewriting of the text and the figures, the local rule and the comparison with $K_{d,d}$ in Section~\ref{sec:local}, the computation for the ring of blocks in Section~\ref{sec:example}, the formalization in Lean, the numerical experiments, checking of the bibliography, and critical readings of the arguments. The author directed the work. No independent expert has reviewed the paper. \formalstatus